\documentclass[11pt]{amsart}
\usepackage[OT1]{fontenc}
\usepackage{lmodern}
\usepackage{fullpage}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,array,enumitem,needspace}
\usepackage[linesnumbered,ruled,vlined]{algorithm2e}
\DontPrintSemicolon
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{15,45,135}
\usepackage[colorlinks=true,allcolors=linkblue,pdfusetitle]{hyperref}
\setlist{itemsep=2pt,topsep=4pt,parsep=0pt}
\allowdisplaybreaks[1]
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\polylog}{\operatorname{polylog}}
\newcommand{\poly}{\operatorname{poly}}

\newcommand{\eps}{\varepsilon}

\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ip}[2]{\left\langle#1,#2\right\rangle}
\newcommand{\cE}{\mathcal E}
\newcommand{\cD}{\mathcal D}
\newcommand{\one}{\mathbf 1}
\newcommand{\ed}{\mathrm{E}}

\newcommand{\tr}{\mathrm{tr}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\stitle}[1]{\par\Needspace{3\baselineskip}\medskip\noindent\textbf{#1}\ }
\title[Almost-Linear Local p-Norm Diffusion]{Almost-Linear Local \texorpdfstring{$p$}{p}-Norm Diffusion}
\author{Rong-Hua Li}
\author{Quanqing Xu}
\author{Yichun Yang}
\author{Junjie Zhou}
\hypersetup{pdftitle={Almost-Linear Local p-Norm Diffusion},
  pdfauthor={Rong-Hua Li, Quanqing Xu, Yichun Yang, Junjie Zhou},
  pdfkeywords={local graph algorithms, flow diffusion, local clustering, minimum-cost flow}}
\date{}
\begin{document}
\begin{abstract}
We study $p$-norm flow diffusion on a connected, simple, unweighted
undirected graph. Given a nonnegative integer source of total mass
$\tau$, we route the mass at cost $|f_e|^p/p$ per edge, allowing each
vertex to absorb up to its degree. For every fixed $p>1$, we compute
a feasible flow and a nonnegative potential with inverse-polynomial
additive primal--dual gap in $\tau^{1+o(1)}\polylog n$ time. At $p=1$
we compute an exact integral optimum. The time bound includes finding
the relevant part of the graph using degree and neighbor queries.

The main difficulty is that flow can leave a vertex after we have
paid to read its adjacency list. We place a temporary barrier on
absorption at each unexplored vertex. Once its absorption reaches half
its degree, switching barriers decreases the optimization potential
by enough to pay for the scan. The same potential pays for the flow
updates between scans.

For seeded clustering we obtain a conductance bound with exponent
$1-1/p$ under a seed overlap assumption. On strongly connected
directed graphs we obtain the corresponding outgoing cut bound with
$O(\tau)$ graph queries. Finally, a sequence of $T$ insertions and
deletions can require $\Omega_p(T\tau)$ queries even for a single
seed and scalar answers, when initialization is charged.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:introduction}

How much of a graph must we explore to find a low-conductance set
near a given set of seeds? One approach is to place mass on the
seeds and let it spread through the graph. In the $p$-norm flow
diffusion of Fountoulakis, Wang, and Yang~\cite{FWY20}, a vertex can
absorb as much mass as its degree, and sending $x$ units across an
edge costs $|x|^p/p$. If we place more mass in a cluster than it can
absorb, the excess must cross its boundary. A small boundary makes
this expensive. The resulting potential differences help us locate
the cluster by a sweep cut. For $p\ge2$, the conductance guarantee
improves from a square root at $p=2$ to an exponent of $1-1/p$.

A useful property of this diffusion is that every vertex with
positive optimal potential absorbs its full degree~\cite{FWY20}.
Thus, if the source has total mass $\tau$, the volume of the support
of an optimal potential is at most $\tau$. If we knew this support,
we could read all its adjacency lists in $O(\tau)$ time. The
difficulty is to find it. Even on a path, repeatedly solving the
problem on the explored region and adding the next vertex can cost
quadratic time in the final volume.

The local coordinate algorithm of Fountoulakis, Wang, and
Yang~\cite{FWY20} depends on the degrees and the curvature of the
objective in the explored region. For $p=2$, Chen, Peng, and
Wang~\cite{CPW21} obtained nearly linear time in the number of edges
of the input graph. They asked how to obtain a strongly local
algorithm with nearly linear dependence on the output cluster size,
and how to solve the diffusion efficiently for larger $p$.
We study the following question, with the locality parameter fixed
by the source before the computation begins.
\begin{quote}\itshape
Can we find the relevant part of the graph and solve $p$-norm flow
diffusion in time almost linear in the source mass $\tau$?
\end{quote}
We answer this question affirmatively for every fixed $p\ge1$.

\Needspace{8\baselineskip}
\subsection{Problem and results}

Let $G=(V,E)$ be a connected, simple, unweighted undirected graph on
$n$ vertices, and write $d_v$ for the degree of $v$ and
$\vol(S)=\sum_{v\in S}d_v$. The input is a sparse list of nonzero
entries of a nonnegative integer vector $\Delta$ with
$1\le\tau=\sum_v\Delta_v<\vol(V)$. Fix an arbitrary orientation of
the edges. A signed flow $f$ has net outflow $\mathsf Bf$, and $a_v$
denotes the mass absorbed at $v$. We minimize
\begin{equation}\label{eq:original-primal}
 P_p^*=\min_{\mathsf Bf+a=\Delta,\;0\le a\le d}
          J_p(f),\qquad J_p(f)=\frac1p\sum_{e\in E}|f_e|^p,
\end{equation}
where $p\ge1$ denotes the \emph{flow exponent}. For $p>1$, its conjugate
$p'=p/(p-1)$ appears in the potential formulation
\begin{equation}\label{eq:objective}
 \min_{u\ge0}\cE_p(u),\qquad
 \cE_p(u)=\frac1{p'}\sum_{\{v,w\}\in E}|u_v-u_w|^{p'}
                   +(d-\Delta)^\top u.
\end{equation}
Write $\cD(u)=-\cE_p(u)$. The maximum of $\cD$ over $u\ge0$ is $P_p^*$, so
a feasible flow and a nonnegative potential bound the optimum from
above and below, respectively. The difference between these bounds
measures the quality of both outputs. For example, if every vertex
can absorb its own mass, taking $f=0$, $a=\Delta$, and $u=0$ gives
a gap of zero. The interesting case is when some $\Delta_v>d_v$.

The graph is accessible through degree and indexed-neighbor queries.
We count queries and arithmetic operations, including evaluations of
powers, as specified in Section~\ref{sec:preliminaries}. The algorithm
receives no preprocessed graph or candidate region. It writes sparse
lists, with omitted entries understood to be zero.

\begin{theorem}[Local diffusion]\label{thm:main}
Fix $p>1$ and $C,A>0$. For $\tau^{-C}\le\delta\le1$, a local
algorithm computes a feasible pair $(f,a)$ for
\eqref{eq:original-primal} and a potential $u\ge0$ satisfying
\[
           \cD(u)\le P_p^*\le J_p(f)\le\cD(u)+\delta .
\]
With probability at least $1-n^{-A}$, the algorithm succeeds in
$\tau^{1+o_{p,C}(1)}\polylog n$ time.
\end{theorem}

In particular, $\cE_p(u)-\min_{x\ge0}\cE_p(x)\le\delta$.
The parameter $\tau$ determines the scale of the diffusion, while
$\delta$ controls the accuracy for that same instance. The time bound
requires no assumption on the maximum degree or local expansion.
Its constants may depend on $p$, in particular as $p$ approaches one.

At $p=1$, moving a unit of mass across any edge costs one. This gives
a minimum-cost flow problem whose dual maximizes a linear function
over nonnegative $1$-Lipschitz potentials.
\begin{equation}\label{eq:endpoint-pair}
 P_1^*=\max\{\cD_1(u):u\ge0,\ |u_v-u_w|\le1\ (vw\in E)\},
 \qquad \cD_1(u)=(\Delta-d)^\top u.
\end{equation}

\begin{theorem}[Exact local transport]\label{thm:endpoint}
Fix $A>0$. At $p=1$, a local algorithm computes an integral feasible
pair $(f,a)$ and an integral feasible potential $u$ such that
\[
                 \sum_e|f_e|=\cD_1(u)=P_1^*.
\]
Each output has $O(\tau)$ nonzero entries. With probability at least
$1-n^{-A}$, the algorithm succeeds in $\tau^{1+o(1)}\polylog n$ time.
\end{theorem}

The dependence on $\tau$ is optimal up to subpolynomial and
logarithmic factors. Even on a star, an additive error of one can
require $\Omega_p(\tau)$ nonzero potential entries
(Proposition~\ref{prop:output-lower}). The same lower bound holds for
the number of graph queries even if we ask only for an estimate of the
optimum (Theorem~\ref{thm:dynamic-lower} with a single round).

\Needspace{15\baselineskip}
\stitle{Local clustering.}
For a nonempty set $A$ of volume at most $\vol(V)/2$, let
$\phi(A)=|\partial A|/\vol(A)$. Here $\partial A$ consists
of the edges with exactly one endpoint in $A$. Suppose a seed set $S$
covers an $\alpha$ fraction of a target cluster $C$ and a $\beta$
fraction of the seed volume lies in $C$. The next consequence
makes the accuracy needed for a sweep cut explicit.

\begin{corollary}[Seeded sweep cut]\label{cor:undirected-sweep}
Fix $p>1$ and let $0<\alpha,\beta\le1$. Suppose nonempty $S,C$
satisfy
\[
 \vol(S\cap C)\ge\max\{\alpha\vol(C),\beta\vol(S)\},
 \qquad \tau=\lceil2/\alpha\rceil\vol(S)\le\vol(V)/2 .
\]
Given $S$ and $\alpha$, a local algorithm finds a nonempty set $A$
with $\vol(A)\le\tau$ and
\[
          \phi(A)\le
          \frac{3p'\,2^{1/p}}{\alpha\beta^{1/p}}\,
                       \phi(C)^{1-1/p}
\]
in $\tau^{1+o_p(1)}\polylog n$ time with high probability.
\end{corollary}

For $p\ge2$ the exponent is the one obtained in~\cite{FWY20}.
The contribution here is the running time for finding such a cut.
An approximate potential can be positive on many vertices of tiny
value. We show that the primal--dual gap allows us to discard these
vertices and recover the volume bound needed for the sweep.
Section~\ref{sec:directed} proves the corollary together with its
directed counterpart.

\stitle{Directed graphs and updates.}
For strongly connected directed graphs, we use nonnegative arc flows
and out-degree capacities. The same exponent holds for outgoing
conductance. We compute a potential and an estimate of the optimum
using $O(\tau)$ out-degree and out-neighbor queries, which is optimal
(Theorem~\ref{thm:directed-queries}). This bound concerns graph access.
The arithmetic cost of our directed algorithm can be much larger.

If the graph changes, how much of the work can be reused? For a
fixed source and $T$ edge insertions and deletions, recomputation
on undirected graphs takes $(T+1)\tau^{1+o(1)}\polylog n$ total
time. On graphs with $n=\Theta_p((T+1)\tau)$, any algorithm can be
forced to make $\Omega_p(T\tau)$ queries, including initialization,
even for a single seed and a scalar answer at each requested version
(Theorem~\ref{thm:dynamic-lower}). The lower bound also applies to
bidirected graphs.

\subsection{Overview of our approach}

In local PageRank, Li, Xu, Yang, and Zhou~\cite{LXYZ26} recursively
solve a smaller problem on the residual. The reason this works is
linearity. If an update $h$ changes the current solution from $x$ to
$x+h$, the residual changes from $r$ to $r-Mh$. The correction
problem has the same operator $M$ and a different source.

For $p$-norm diffusion, consider a single edge whose potential
difference is $z$. At optimality the flow on this edge is
$\phi(z)=\operatorname{sgn}(z)|z|^{1/(p-1)}$. Increasing the
difference by $h$ changes the flow by
\begin{equation}\label{eq:shifted-law}
                         \phi(z+h)-\phi(z).
\end{equation}
For $p>2$ and small $h>0$, this change is $h^{1/(p-1)}$ at $z=0$
and is asymptotic to $h/(p-1)$ at $z=1$. Their ratio grows without
bound as $h$ decreases. Thus the correction depends on the old
difference on each edge. Specifying a new source alone loses that
information.

We work directly with the flow. Conservation is linear for every
$p$, and adding an edge at zero flow preserves it. We can therefore
continue optimizing the current flow whenever we discover new edges.
This leaves two questions. When should we pay to read a new adjacency
list? How do we know when the unread edges can no longer improve the
answer appreciably?

\stitle{When to read a vertex.}
A natural rule is to read the list of $v$ once it absorbs half its
degree. At any given time the mass bounds the total degree of such
vertices. But a later circulation may move that mass elsewhere and
trigger new scans. We need to account for every vertex that has ever
reached the threshold. We put a temporary barrier on absorption at
an unread vertex. Once its absorption reaches the threshold, we
replace the barrier by a cheaper one. This decreases the optimization
potential by an amount proportional to $d_v$, even if all the mass
subsequently leaves $v$.

We combine the barriers with $Q\log(J_p-F)$, where $F$ is a trial
value for the optimum and $Q=\widetilde O(\tau)$. Both the barrier
switches and the improving circulations decrease this potential.
The resulting bound pays for all scans and all flow updates together.
We implement the circulations using dynamic min-ratio cycles. An
affine dependence on a single scalar lets us change the weight of
the cost term without updating every edge.

\stitle{When to stop.}
If the current flow has cost at most $F+e$, it gives the upper bound
needed for bisection. Otherwise, when no sufficiently improving
circulation remains, we recover a potential on the explored graph.
An unread boundary vertex still has its temporary barrier, and its
absorption is bounded away from capacity. Together these facts give
a common upper bound on all boundary potentials. Subtracting that
bound and taking the positive part makes the potential zero at both endpoints of
every unread edge. We show that the remaining dual value exceeds
$F$. Bisection retains the best upper and lower bounds, and one
maximum-flow computation recovers a feasible flow at the requested
accuracy.

\subsection{Related work}\label{sec:related}

\stitle{Local flow diffusion.}
The closest comparison is with the coordinate algorithm of
Fountoulakis, Wang, and Yang~\cite{FWY20}. For $p\ge2$ it increases
one vertex potential at a time, smoothing the objective near zero
when $p>2$. Monotonicity keeps the updates within the support of the
smoothed optimum. For expected additive objective error $\delta$,
their running time is
\[
 O\!\left(\frac{\tau\bar d^{\,2}}{\gamma}
          \left(\frac{\tau}{\delta}\right)^{1-2/p}
          \log\frac{2}{\delta}\right)
\]
by Theorem~6 of the conference paper and Corollary~15 of the full
version. Here $\bar d$ is the maximum degree on that support and
$\gamma$ is a local strong-convexity parameter. At $p=2$ the power
of $\tau/\delta$ disappears, but the factor $\bar d^{\,2}/\gamma$
remains. For the integer sources and unweighted graphs considered
here, Theorem~\ref{thm:main} removes both dependencies for every
fixed $p\ge2$ and also covers $1<p<2$.

Chen, Peng, and Wang~\cite{CPW21} solve quadratic flow diffusion in
$\widetilde O(m)$ time by vertex elimination and accelerated proximal
steps, where $m$ is the number of edges of the input graph. In
Section~1.4 of their full version they discuss the two questions
raised in our introduction. Our bound uses the prescribed source
mass. In Corollary~\ref{cor:undirected-sweep} this mass is
$\lceil2/\alpha\rceil\vol(S)$, which is controlled by the target
volume for fixed overlap parameters. The set returned by the sweep
may be smaller.

A related locality bound appears in the personalized PageRank
algorithm of Li, Xu, Yang, and Zhou~\cite{LXYZ26}. For a unit source,
reserving residual on the scale of $\eps d_v$ at each admitted
vertex limits the explored volume to $O(1/\eps)$. With idealized
linear solves, their expected work is $(1/\eps)^{1+o(1)}$,
independent of the teleportation probability. In our problem,
normalizing the mass to one gives absorption $d_v/\tau$ at each
vertex of positive optimal potential. Thus $1/\tau$ plays the
corresponding role in the volume bound. The accuracy of the
optimization is specified separately by $\delta$.

\stitle{Flow-based clustering.}
LocalImprove~\cite{OZ14} and SimpleLocal~\cite{VGM16} expand a
boundary vertex when its edge to the sink saturates. Veldt, Klymko,
and Gleich~\cite{VKG19} add penalties for excluding seeds from the
cut. In these algorithms the flow to the sink controls the explored
volume. In our optimization a circulation can reverse an earlier
transfer to the sink. The decrease at a barrier switch accounts for
the scan even in that case.

Wang et al.~\cite{WFHMR17} gradually release edge capacity in a
push--relabel diffusion. Liu and Gleich~\cite{LG20} use nonlinear
pushes for a cut objective with fixed terminal values and a
degree-weighted sparsity penalty. The stopping threshold enters
their work bound. Other variants use node attributes to weight
edges for cluster recovery~\cite{YF23} or query-dependent weights
for graph retrieval~\cite{QAFD26}. On hypergraphs, Liu et
al.~\cite{LVSLG21} study strongly local quadratic diffusions, and
Fountoulakis, Li, and Yang~\cite{FLY21} relate hypergraph flow
diffusion to sweep cuts. Chaitanya, Dalleiger, and Ruiz~\cite{CDR26}
activate boundary vertices by their subgradient scores in a
regularized hypergraph problem.

For directed graphs, Lau, Tung, and Wang~\cite{LTW23,LTW24} prove
Cheeger inequalities and give algorithms for global directed
partitioning via reweighted eigenvalues and flows. Their weighted
edge expansion takes the smaller of the incoming and outgoing
boundary weights. Our seed set fixes a direction of interest.
Section~\ref{sec:directed} bounds the number of arcs leaving a sweep
set relative to its out-volume.

\stitle{Optimization on a supplied graph.}
For prescribed demands, Kyng et al.~\cite{KPSW19} developed adaptive
preconditioning for power-cost flows. In diffusion the absorption
vector, and hence the net demand at each vertex, is itself unknown.
Chen et al.~\cite{CKL22} give almost-linear algorithms for exact
minimum-cost flow and high-accuracy convex flows. We use their
integer flow algorithm for the final recovery step. During discovery
we use the dynamic shortest-path structures of Kyng, Meierhans, and
Probst Gutenberg~\cite{KMPG24} and the min-ratio cycle algorithm of
Kyng et al.~\cite{KMPS26}. Section~\ref{sec:tools-proof} explains
the extension to our changing objective.

Van den Brand, Liu, and Sidford~\cite{BLS23} study threshold
detection for incremental minimum-cost circulation. Almost-linear
total bounds are known for thresholded minimum-cost flow under
insertions~\cite{CKLMP24} and under deletions~\cite{BCKLMPGS24}.
For $p\ge2$, van den Brand et al.~\cite{BCKLPGSS24} also give an
incremental threshold algorithm for smoothed $p$-norm flows.
These bounds count the supplied edges. In Section~\ref{sec:dynamic}
the graph is accessed by queries, insertions and deletions may
alternate, and the algorithm must answer at successive versions.
The cost of learning the initial graph is part of the lower bound.

\stitle{Organization.}
Section~\ref{sec:preliminaries} gives the duality and algorithmic
tools. Section~\ref{sec:superquadratic} develops the algorithm for
$p\ge2$ and proves its guarantees in Section~\ref{sec:proofs-main}.
Section~\ref{sec:other-exponents} treats $1<p<2$ and $p=1$.
Section~\ref{sec:directed} proves the sweep and directed query
bounds. Section~\ref{sec:dynamic} considers graphs subject to updates.

\stitle{AI declaration.}
The authors used OpenAI's GPT-6-Astra to develop the algorithms
and proofs and to draft and revise the manuscript. Some parts of
the work have been checked and understood by the authors.
\section{Preliminaries}\label{sec:preliminaries}

For the orientation fixed in Section~\ref{sec:introduction}, the
column of $\mathsf B$ for an edge $vw$ is $\mathbf e_v-\mathbf e_w$.
Thus $(\mathsf B^\top u)_{vw}=u_v-u_w$. We write $\vol(G)=\vol(V)$
and always use degrees in the input graph, even when we have seen
only part of it. Reading the list of $v$ requires one degree query
and $d_v$ indexed-neighbor queries. The source list has at most
$\tau$ entries by integrality.

We use the arithmetic-operation model, with exact arithmetic,
comparisons, integer rounding, and power-function evaluations. Vertex
labels and dictionaries contribute $\polylog n$ factors.
All logarithms are natural unless a base is shown.
The notation $Q^{o(1)}$ includes the subpolynomial overhead of the
graph tools below. Constants may depend on the fixed exponent $p$
and the fixed accuracy and failure exponents.

\subsection{Flows and potentials}

We use a feasible flow to bound the optimum from above and a vertex
potential to bound it from below. The next identity separates the
difference between these bounds into an error on each edge and an
error at each vertex.

For $p>1$, let $p'=p/(p-1)$ and write
$j(s)=|s|^p/p$, $h(t)=|t|^{p'}/p'$, and
$\varphi_p(s)=j'(s)=\operatorname{sgn}(s)|s|^{p-1}$.
We omit the subscript $p$ from $J_p,P_p^*,\cE_p$ when it is fixed.
The functions $j$ and $h$ are convex conjugates, so
\begin{equation}\label{eq:fenchel}
 j(s)+h(t)-st\ge0.
\end{equation}
Define the dual objective by
\begin{equation}\label{eq:original-dual}
 \cD(u)=(\Delta-d)^\top u-\sum_e h((\mathsf B^\top u)_e)
       =-\cE(u),\qquad u\ge0.
\end{equation}

\begin{lemma}[Flow--potential duality]\label{lem:duality}
For $p>1$, the minimum flow cost and maximum potential value satisfy
\[
 P^*=\min_{\mathsf Bf+a=\Delta,\;0\le a\le d}\sum_e j(f_e)
     =\max_{u\ge0}\left((\Delta-d)^\top u
                         -\sum_e h((\mathsf B^\top u)_e)\right),
\]
and both optima are attained. For every feasible pair $(f,a)$ and
every $u\ge0$, the gap is
\begin{equation}\label{eq:flow-potential-gap}
 \begin{split}
 J(f)-\cD(u)
 &=\sum_e\bigl[j(f_e)+h((\mathsf B^\top u)_e)
                         -f_e(\mathsf B^\top u)_e\bigr]
       +\sum_v(d_v-a_v)u_v\ge0.
 \end{split}
\end{equation}
In particular, $\cD(u)\le P^*\le J(f)$.
\end{lemma}

At optimality every term in~\eqref{eq:flow-potential-gap} vanishes.
In particular, $u_v>0$ implies $a_v=d_v$, and equality
in~\eqref{eq:fenchel} gives
\[
 (\mathsf B^\top u)_e=\varphi_p(f_e),\qquad
 f_e=\operatorname{sgn}((\mathsf B^\top u)_e)
                     |(\mathsf B^\top u)_e|^{1/(p-1)} .
\]
This is the relation used in~\eqref{eq:shifted-law}. At an approximate
solution the same identity bounds $\sum_v(d_v-a_v)u_v$, which we
use to control the volume of a sweep cut.

Inside the algorithm we allow absorption slightly below zero, so a
new vertex can enter strictly inside its permitted interval at
absorption zero. The next lemma shows why its flow cost still gives
an upper bound on the original optimum.

\begin{lemma}[Removing negative absorption]\label{lem:negative-removal}
Let $f\in\R^E$ and $a\in\R^V$ satisfy
$\mathsf Bf+a=\Delta$ and $a\le d$, with no lower bound on $a$.
There is a pair $(\bar f,\bar a)$ satisfying
\[
 \mathsf B\bar f+\bar a=\Delta,\qquad 0\le\bar a\le d,
 \qquad |\bar f_e|\le|f_e|\quad(e\in E).
\]
Consequently $P_p^*\le J_p(\bar f)\le J_p(f)$ for every $p\ge1$.
\end{lemma}

Both lemmas are proved in Section~\ref{sec:basic-proofs}. The second
lets us use a cost bound throughout the search and postpone the
construction of a feasible output until Section~\ref{sec:recovery}.

To describe a local computation, let $H$ be the vertices whose
adjacency lists have been read completely.
The represented set $S$ contains all source vertices, $H$, and the
neighbors found while reading $H$. The \emph{frontier} is $U=S\setminus H$.
Write $E(H)$ for all known edges, namely those with an endpoint in
$H$, and let $m=|E(H)|$ and $N=|S|$. A potential supported on $H$
has zero difference on every unknown edge, so its objective on the
original graph can be evaluated from the known graph.

Add a ground vertex and an edge from each represented vertex to ground.
The flow on this edge is $a_v$. The ground vertex has net
outflow $-\tau$. With the ground row removed, the augmented incidence matrix
is $\mathsf A=[\mathsf B\ I]$. Updates preserving
$\mathsf A(f,a)=\Delta$ are circulations, which are exactly the
updates supplied by the next tool.

\subsection{Graph tools}

Let $z=(f,a)$ be the flow on the augmented graph. A circulation
$c\in\ker\mathsf A$ preserves its conservation equations. For a
gradient $g$ and positive lengths $L_i$, write $L=\diag(L_i)$.
To measure progress per unit of movement, we minimize
\[
 \mathcal R(g)=\min_{0\ne c\in\ker\mathsf A}
       \frac{g^\top c}{\|Lc\|_1}.
\]
The numerator is the first-order change in the objective and the
denominator is the weighted length of the update. Decomposing a
circulation along its signs into cycles shows that one cycle has
ratio at most that of the circulation. This explains the term
\emph{min-ratio cycle}. A negative ratio of large magnitude gives
an improving direction. Conversely, if every ratio is small in
absolute value, the gradient is close to a vector of potential
differences. We use the second outcome to stop the search.

We extend the dynamic construction of Kyng, Meierhans, Probst Gutenberg,
and Sulser~\cite[Theorems~4.5 and~5.2]{KMPS26}, which uses~\cite{KMPG24}. Its flow representation
applies a circulation implicitly and reports a coordinate's current
value only when that coordinate has moved far enough from its last
reported value. This avoids touching every edge of a long cycle.
Our gradient has the form $g_0+t g_1$, with a single changing scalar
$t$. The following extension supports that form. For reporting, $z_i$
denotes the current coordinate value and $x_i$ its last reported
value. The tolerance $\epsilon_{\tr}$ specifies how far these may
differ in the length $L_i$. A local update changes one coordinate's
length or gradient coefficients, or inserts an edge at flow zero.
The proof is in Section~\ref{sec:tools-proof}.

\Needspace{10\baselineskip}
\begin{lemma}[Affine min-ratio queries]\label{eng:affine}
Consider an augmented graph with at most $Q$ vertex and edge records,
positive lengths $L_i$ of logarithmic range $\polylog Q$, and
coefficient vectors $g_0,g_1$. Fix a reporting tolerance
$\epsilon_{\tr}>0$ and a query tolerance $q>0$.
There is $\chi_Q=Q^{o(1)}$ such that a query at scalar $t$ either returns an implicit
nonzero circulation $c$ with
\[
 (g_0+t g_1)^\top c\le-qD_c,
\]
where $D_c$ bounds the weighted length of the represented walk
before cancellation, and hence $D_c\ge\|Lc\|_1$, or reports
\begin{equation}\label{eng:stored-failure}
 |(g_0+t g_1)^\top d|\le\chi_Qq\|Ld\|_1
 \quad\text{for all }d\in\ker\mathsf A.
\end{equation}
Initialization takes $Q\chi_Q^{O(1)}$ time. A local update or cycle
application takes $\chi_Q^{O(1)}$ expected amortized time apart from
reports. A scalar query takes $\polylog Q$ time. If each accepted circulation
is scaled to have gradient work $-\Gamma$, applying $T$ such
circulations reports at most
$\chi_Q^{O(1)}T\Gamma/(q\epsilon_{\tr})$ coordinate values and maintains
\[
 L_i|z_i-x_i|\le\epsilon_{\tr}.
\]
Each report gives the current value $z_i$ and costs
$\chi_Q^{O(1)}$ time. New edges enter at zero flow. We change an
existing coordinate's attributes only when it is reported.
\end{lemma}

The reported work includes changes in the underlying representation.
We restart after $\Theta(Q)$ local updates to respect the update
horizon of the source construction. The guarantee allows the adaptive
updates generated by the algorithm. We use its expected amortized
bound, and bound total running time by capped independent retries.
Section~\ref{sec:tools-proof} explains how to maintain affine candidate ratios using
the dynamic planar convex hull of Overmars and van Leeuwen~\cite{OVL81}.

\stitle{Recovering potentials.}
A failed min-ratio query bounds the gradient on every circulation.
Lemma~\ref{tool:difference} converts such a bound into a potential
$y$ with small coordinatewise residual, of the form
\[
 |g_i-(\mathsf A^\top y)_i|\le\rho L_i.
\]
The lemma allows a factor of $17/16$ in the tolerance $\rho>0$. These constraints can be written as
shortest-path inequalities with no negative cycle. We use the
negative-weight shortest-path algorithm of Haeupler,
Jiang, and Saranurak~\cite[Theorem~1.1]{HJS26} to recover $y$ once, at termination.
The relaxed version needed here takes $Q^{1+o(1)}$ time when the
weights and positive tolerance have logarithmic range $\polylog Q$.
Section~\ref{sec:tools-proof} states the reduction precisely.

\stitle{Integer flows.}
For a supplied graph with $M$ edges and polynomially bounded integer
costs, capacities, and demands, the algorithm of Chen et
al.~\cite[Theorem~1.1 and Section~4.3]{CKL22} computes an exact integer
minimum-cost flow in $M^{1+o(1)}$ time with high probability.
We use the numbering of the full version. For $p>1$ we need only
the special case of routing a prescribed amount subject to integral
capacities, with all costs zero. At $p=1$ we replace each graph
edge by two opposite unit-cost arcs and add zero-cost absorption
arcs to ground. Both calls use only edges already discovered.
\section{Local diffusion for \texorpdfstring{$p\ge2$}{p at least 2}}
\label{sec:superquadratic}

Throughout this section $p\ge2$ is fixed. We grow a graph from the
sources and maintain a flow on it. Reading the adjacency list of a
frontier vertex $v$ costs $d_v$ operations. A circulation can send
mass to $v$ and a later circulation can take it away. The central
question is how to bound the total degree of the vertices we read
over the entire computation.

We first design a rule that pays for each scan when it occurs. We
then bound the total number of scans and optimization steps, show
how to implement the steps efficiently, and prove that the solution
extends to the original graph. Section~\ref{sec:completion} gives
the complete algorithm.

\subsection{When to read an adjacency list}
\label{sec:discovery-idea}

We want each expansion to decrease a potential by an amount we can
charge to the scan. A temporary penalty on frontier absorption
should have three properties. Inserting a vertex
at absorption zero should add no penalty. Absorbing half its capacity
should accumulate penalty proportional to that capacity. After
expansion, the penalty should be replaced by a smaller one while
keeping the current flow feasible.

To see why a barrier is suitable, consider absorption $-1<a<c$ and
the convex function
\[
 \widehat C_c(a)=-c\log(1-a/c)-\log(1+a).
\]
It is zero at $a=0$, its derivative is zero there, and
$\widehat C_c(c/2)=c\log2-\log(1+c/2)=\Omega(c)$.
The two logarithms keep the absorption inside its interval.
The factor $c$ in the first term makes the cost of reaching half
capacity proportional to the cost of reading a degree-$c$ vertex.

The algorithm uses a slightly stronger power barrier $C_c$, with
the same properties, and an ordinary interval barrier $E_c$ after
expansion. The power form also controls the range of lengths supplied
to the dynamic graph routine. Their formulas are in Section~\ref{sec:discovery}.
Let $e\in(0,1]$ be the additive tolerance for a threshold computation.
Choose $\lambda=\Theta(\log((\tau+2)/e))$ with a sufficiently large
constant and give a frontier vertex penalty $\lambda C_c(a)$.
When its absorption reaches $c/2$, replace this penalty by $E_c(a)$.
The flow does not change, and
\begin{equation}\label{idea:switch}
 \lambda C_c(a)-E_c(a)\ge\lambda c/8
 \qquad(a\ge c/2).
\end{equation}
This decrease pays for reading the adjacency list.

The lower bound $a>-1$ puts zero absorption strictly inside the
interval.
A newly encountered nonsource vertex enters at $a=0$, and each new
edge enters at flow zero. Conservation still holds, and all the
new penalties are zero. Thus discovering a neighbor does not require
solving a new feasibility problem. Negative absorption is only an
internal device. Lemma~\ref{lem:negative-removal} ensures that the
maintained cost still upper-bounds the original optimum.

An unread vertex may have degree much larger than $\tau$. We
query its degree before deciding whether to read its row. Internally we use $c_v=\min\{d_v,16Q\}$, where
$Q=\Theta(\lambda\tau)$ is the
budget chosen below. A capped vertex cannot reach $c_v/2$ while the
current represented graph fits this budget. Indeed, conservation and
$a_v>-1$ give
\[
 a_v<\tau+N,
\]
where $N$ is the number of represented vertices. The cumulative
budget will imply $\tau+N\ll8Q$. Consequently every vertex that is
expanded has $c_v=d_v$, and the decrease in~\eqref{idea:switch}
pays its original degree. This argument is applied before the row
is read, so it does not assume in advance that the next row is small.
\subsection{A common bound on scans and flow updates}
\label{sec:joint-idea}

How much can the potential decrease over the whole computation?
Fix a threshold $F\ge0$ and a tolerance $e$. A single call will
produce one of two answers.
\[
 \text{Either }P^*\le F+e,
 \qquad\text{or find }w\ge0\text{ with }\cD(w)>F.
\]
Here and below $J=J_p(f)$. Lemma~\ref{lem:negative-removal} gives
the first alternative whenever $J\le F+e$.
While the cost is larger, put
\begin{equation}\label{idea:potential}
 \Phi=Q\log(J-F)+\Psi,\qquad \mu=\frac{J-F}{Q},
\end{equation}
where $\Psi$ sums the current edge and absorption barriers.
The edge barriers keep flows in a large interval and vanish at zero.
Their exact size will matter only in the proof.

The logarithm measures a decrease in cost relative to the remaining
gap $J-F$. Differentiating gives
\[
 \nabla\Phi=\frac1\mu\nabla J+\nabla\Psi.
\]
A min-ratio cycle supplies a feasible direction with sufficiently
negative first-order change. A suitable step decreases $\Phi$ by
at least $\Gamma/2$, where $\Gamma^{-1}=\tau^{o(1)}$.
An expansion contributes the separate decrease
$\lambda d_v/8$ from~\eqref{idea:switch}. Both kinds of progress can
therefore be counted in the same inequality.

\stitle{Starting from a small feasible region.}
Circulation updates preserve conservation, so they require a feasible
starting flow. Constructing one must also be local. Start a search
at each source and continue a source component only while its known
absorption capacity is less than twice its source mass. Charge each
row to that component's source mass before scanning it, and merge
components when searches meet. The total degree read is less than
$2\tau$. A newly encountered high-degree vertex may provide enough
capacity to stop the search without reading its row.

Distribute each component's source proportionally to its known
capacities and route the imbalance on a discovered spanning tree.
The absorptions are at most half capacity, and every edge carries
at most $\tau$. If a search instead reveals the whole graph, its
volume is already less than $2\tau$, and the source can be
distributed over that graph. In either case,
$J_0\le(\tau+2)^{O_p(1)}$ and $\Psi_0=O(\lambda\tau)$.
Section~\ref{sec:discovery} gives the construction and its bounds.

Let $R$ be the cumulative original degree read, including the
initial $R_0<2\tau$, and let $T$ count accepted circulations.
The barriers on expanded vertices can be negative, but each is bounded below
by $-O(\log Q)$. The other barriers are nonnegative. Until the
cost stopping condition is met, $J-F$ remains at least a constant
multiple of $e$. Comparing this lower bound on $\Phi$ with its
initial value gives
\begin{equation}\label{idea:budget}
 \frac{\Gamma}{2}T+
       \bigl(\lambda/8-O(\log Q)\bigr)(R-R_0)
 \le O\!\left(Q\log\frac{\tau+2}{e}\right).
\end{equation}
Taking $\lambda$ large enough makes the coefficient of $R-R_0$
positive. With $Q=\Theta(\lambda\tau)$ and the constants chosen in
Section~\ref{sec:discovery}, this implies
\[
 R=O\!\left(\tau\polylog\frac{\tau+2}{e}\right),
 \qquad T=\tau^{1+o(1)}
\]
for inverse-polynomial $e$. It also proves that the represented
graph always fits the budget $Q$. The induction first applies
\eqref{idea:budget} immediately after a barrier switch and before
the corresponding row scan. This closes the large-degree argument
above.

\subsection{Updating the flow without scanning the whole region}
\label{sec:maintenance-idea}

The budget bounds the number of circulations. To obtain almost-linear
total time, each must be implemented without a pass over all known
edges. Two quantities would otherwise force such a pass. The scalar
$1/\mu$ changes after every update and therefore changes every
normalized gradient. Also, computing the new power cost $J$ directly
would inspect every flow changed along the circulation.

We handle the changing gradient by separating its two parts. At a
reported coordinate value $x_i$, store the barrier derivative
in $g_{0,i}$ and the cost derivative in $g_{1,i}$. The maintained
gradient has the form
\[
 g_0+t g_1,\qquad t\approx1/\mu.
\]
The affine min-ratio interface of Lemma~\ref{eng:affine} handles a
change in $t$ by one query. It does not update every edge. The
approximation here comes from keeping a coordinate's derivative
until that coordinate is reported again.

To maintain the cost, use the tangent at the last reported flow $x_e$,
\[
 j(x_e)+j'(x_e)(f_e-x_e).
\]
The sum of these tangents is affine in the current flows, so we can
update it by summing the tangent slopes along the circulation.
When an edge is reported, update just that edge's tangent.

The reporting rule controls the error by measuring movement in the
length
\begin{equation}\label{idea:metric}
 k_p(x,\mu)=\mu^{-1/2}(|x|+\mu^{1/p})^{(p-2)/2},
\end{equation}
together with the barrier length. For $p\ge2$, a movement of size
$s/k_p(x,\mu)$ has Taylor remainder $O_p(\mu s^2)$.
The sum of all tangent errors is therefore a small fraction of
$Q\mu=J-F$. This gives a cost interval $[J_L,J_U]$ and an adequate
estimate $\widehat\mu$ without reading all current flows.

Lengths are maintained relative to a fixed reference scale
$\bar\mu$. We rebuild when the gap changes by a constant factor.
One step changes $\log\mu$ by $O(\Gamma/(qQ))$, where $q$ is the
min-ratio tolerance. Hence a rebuild can be charged to the intervening
updates. The same argument counts repeated increases and decreases
of the gap. The complete maintenance bound is
\begin{equation}\label{idea:maintenance}
 (Q+T+I)\chi_Q^{O(1)}\polylog Q,
\end{equation}
where $I$ counts graph insertions and barrier switches.
The discovery bound gives $I=O(\tau+R)$.
Section~\ref{sec:engine} proves the step and maintenance estimates.

\subsection{Stopping without exploring the remaining graph}
\label{sec:stopping-idea}

Suppose the cost is still above the threshold, but the min-ratio
query finds no sufficiently improving circulation. The shortest-path
tool then recovers an approximate dual potential $\pi$ on the known
graph. A frontier vertex can have nonzero potential under $\pi$.
Extending $\pi$ by zero outside the known graph could then incur an
unknown cost on every unread incident edge.

The frontier penalty resolves this problem as well. If no expansion
is pending, the reporting guarantee implies $a_v<3c_v/4$ for each
frontier vertex. In this range the positive part of $C_{c_v}'(a_v)$
is bounded by an absolute constant. Approximate stationarity on its
absorption edge consequently gives
\[
 (\pi_v)_+=O(\lambda\mu)\qquad(v\in U).
\]
Choose a common bound $M=O(\lambda\mu)$ and set
\[
 w=(\pi-M)_+.
\]
The resulting potential vanishes on the whole frontier. Its support
lies in fully read rows, and every edge on which it has a nonzero
difference is known.

It remains to show that this truncation loses little. A direct sum
of errors proportional to frontier capacities would
be too expensive. One unread vertex may have degree much larger
than $\tau$. Instead, use conservation before bounding the gap.
It gives
\begin{equation}\label{idea:clipping}
 J-\cD(w)\le
 H_E+\tau M+
 \sum_{v\in H}(d_vw_v-a_v\pi_v)-\sum_{v\in U}a_v\pi_v,
\end{equation}
where
$H_E=\sum_e[j(f_e)+h((\mathsf B^\top\pi)_e)
                     -f_e(\mathsf B^\top\pi)_e]$
is the sum of edgewise conjugacy gaps.
The common shift is charged only to the source mass through $\tau M$.
The expanded-vertex terms are charged to the already bounded region.
At exact stationarity, the frontier derivative and absorption have
the same sign, so $-a_v\pi_v\le0$. Approximate stationarity makes
this term at most a small multiple of $\mu$, independently of $c_v$.

With the parameters above, the right side of~\eqref{idea:clipping}
is less than $Q\mu/2$. Therefore
\[
 \cD(w)>J-\frac{J-F}{2}>F.
\]
This is the required lower bound on the original optimum. The
argument needs only one recovered potential per threshold computation.
The detailed bounds appear in Section~\ref{sec:duality-proof}.

\subsection{The complete algorithm}
\label{sec:completion}

We now collect the preceding steps. Let \textsc{Prepare} construct
or materialize a state satisfying conservation and the barrier bounds, test its cost, finish all eligible
expansions, and initialize the min-ratio structure and tangent sums.
An expansion first switches the barrier and charges the degree, then
reads the row and inserts its new records at zero.
Every expanded row is completed before the next cycle query.
The report and restart order is specified in
Section~\ref{sec:accounting}.

\begin{algorithm}[H]
\caption{One threshold computation for $p\ge2$}\label{alg:threshold}
\KwIn{Threshold $F\ge0$, tolerance $e$, and the local initial flow}
Run \textnormal{\textsc{Prepare}} and return \textnormal{\textsc{Cost}} if $J\le F+e$\;
\While{no answer has been returned}{
  \If{the scale or update horizon requires a restart}{
    Materialize the flow and run \textnormal{\textsc{Prepare}}\;
    \If{$J\le F+e$}{\Return{\textnormal{\textsc{Cost}}}\;}
  }
  Obtain the current cost interval $[J_L,J_U]$\;
  \If{$J_U\le F+3e/4$}{\Return{\textnormal{\textsc{Cost}}}\;}
  Expand all eligible vertices from the last flow reports\;
  Refresh $[J_L,J_U]$ and set $\widehat\mu=((J_L+J_U)/2-F)/Q$\;
  \If{the scale or update horizon requires a restart}{
    Materialize the flow and run \textnormal{\textsc{Prepare}}\;
    \If{$J\le F+e$}{\Return{\textnormal{\textsc{Cost}}}\;}
    Continue to the next iteration\;
  }
  Query the affine min-ratio structure at $t=1/\widehat\mu$\;
  \eIf{an improving circulation is returned}{
    Apply a step of gradient work $-\Gamma$\;
    Refresh the reported coordinates and their tangents\;
  }{
    Recover $\pi$, set $w=(\pi-16\lambda\widehat\mu)_+$,
      and \Return{$w$}\;
  }
}
\end{algorithm}

\begin{lemma}[Threshold alternative]\label{thm:threshold}
For fixed $p\ge2$, inverse-polynomial $e$, and
$0\le F\le(\tau+2)^{O_p(1)}$, Algorithm~\ref{alg:threshold} returns
either $P^*\le F+e$ or $w\ge0$ with $\cD(w)>F$ in expected
$\tau^{1+o(1)}\polylog n$ time. Its total degree read is
$O(\tau\polylog((\tau+2)/e))$.
\end{lemma}

The proof in Section~\ref{sec:proofs-main} combines the discovery
budget, the update bound, and the final dual bound.

\Needspace{5\baselineskip}
\stitle{From thresholds to an approximation.}
Let $[l,b]=[0,J_0]$ and store $w=0$ and the initial flow.
Use $e=\delta/8$. At $F=(l+b)/2$, a cost answer replaces $b$ by
$\min\{b,F+e\}$ and keeps the flow witnessing the smaller bound.
A potential answer replaces $l$ by $F$ and stores the returned $w$.
Thus the stored flow and potential satisfy
\begin{equation}\label{eq:bisection-invariant}
       l\le\cD(w)\le P^*\le J_p(f)\le b .
\end{equation}
The two witnesses can come from different calls and even different
explored regions. We extend each by zero outside its own region.

The interval width satisfies $\omega'\le\omega/2+e$. After
$O(\log((\tau+2)/\delta))$ calls the width is at most $\delta/2$.
The stored potential already has the required accuracy. To return
a feasible flow as well, we spend the remaining $\delta/2$ on
removing negative absorptions. Section~\ref{sec:recovery} shows how
a single maximum-flow computation on the stored graph suffices.

Each threshold call can start from the same initial flow. Its time
bound includes all discovery work afresh. Both types of answer are
verifiable on the known graph, so we can cap each attempt and retry
independently. Section~\ref{sec:accounting} gives the resulting
high-probability bound.
\subsection{Proofs}\label{sec:proofs-main}

We first prove the two duality facts used in
Section~\ref{sec:preliminaries} and the output lower bound.
The proof of Lemma~\ref{thm:threshold} has three parts.
Lemma~\ref{lem:joint-bank} bounds the total degree scanned and the
number of accepted circulations, assuming a decrease at each step.
Lemma~\ref{eng:engine} establishes this decrease and bounds the work
of maintaining the flow. Lemma~\ref{lem:terminal-dual} proves that
a failed cycle search yields a valid potential on the original graph.
We finish with the running time and the recovery of a feasible flow.

\subsubsection{Duality and output size}\label{sec:basic-proofs}

The two formulation lemmas from Section~\ref{sec:preliminaries}
follow from convex duality and flow decomposition.

\begin{proof}[Proof of Lemma~\ref{lem:duality}]
Conservation gives
$f^\top\mathsf B^\top u=(\Delta-a)^\top u$. Substituting this
identity into $J(f)-\cD(u)$ gives~\eqref{eq:flow-potential-gap}.
All terms are nonnegative by Fenchel's inequality and $0\le a\le d$.
It remains to prove equality and attainment of the optima.

Since $\tau<\vol(G)$, the vector $a=\tau d/\vol(G)$ lies strictly
between zero and $d$. The vector $\Delta-a$ has sum zero, so it can
be routed on a spanning tree of the connected graph. The power objective is coercive in $f$, so a primal optimum
exists. The strictly feasible point above gives strong duality and
dual attainment by Slater's condition~\cite[Section~5.2.3]{BV04}. Minimizing the Lagrangian over $f$ and over
$a\in[0,d]$ gives the unrestricted-potential dual
\[
 \Delta^{\mathsf T}\pi-\sum_e h((\mathsf B^{\mathsf T}\pi)_e)
                              -\sum_v d_v(\pi_v)_+.
\]
Taking $\pi_+$ preserves the capacity term, increases or preserves
the source term, and contracts each edge difference. The maximum
over nonnegative potentials therefore equals the unrestricted
maximum, as claimed.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:negative-removal}]
Orient each nonzero edge along its flow. Cancel directed cycles while
preserving divergence and never increasing an edge magnitude.
Decompose the remaining acyclic flow into source-to-demand paths for
the divergence $\Delta-a$.
At a vertex where $a_v<0$, the positive divergence is
$\Delta_v+(-a_v)$. Mark the portion $-a_v$ as auxiliary source and
remove that amount of its outgoing path flow. At each destination
decrease the absorption by the removed path amount. A destination
has demand $a_w-\Delta_w>0$, and the total removal is no greater
than that demand, so its new absorption remains at least
$\Delta_w\ge0$. At an auxiliary source the new absorption is zero.
All other absorptions are unchanged. No edge magnitude increases,
and the remaining paths originate from at most $\tau$ units of
source mass. In particular, each remaining magnitude is also at
most $\tau$.
\end{proof}

\begin{proposition}\label{prop:output-lower}\label{end:lower}
For each fixed $p\ge1$, there are inputs with $n=\Theta(\tau)$
on which every feasible potential of objective error at most one
has $\Omega(\tau)$ nonzero entries.
\end{proposition}
\begin{proof}
Take a star with $2k$ leaves. Give $k$ leaves two units of source
mass each and orient their edges toward the center.
Then $\tau=2k<4k=\vol(G)$. The potential $u^*$ equal to one on
source leaves and zero elsewhere is optimal. Sending one unit from
each source leaf to the center gives its matching primal solution.

For $p>1$, write $D_h(x,y)=h(x)-h(y)-h'(y)(x-y)$. The gap is
\[
 \cE(u)-\cE(u^*)=
 \sum_e D_h((\mathsf B^\top u)_e,(\mathsf B^\top u^*)_e)
       +\nabla\cE(u^*)^\top(u-u^*).
\]
All terms are nonnegative. If a source leaf is omitted and the hub
has value $t\ge0$, that edge contributes
$D_h(-t,1)=t^{p'}/p'+t+1/p\ge1/p$.
At most $p$ source leaves can therefore be omitted at error one.

For $p=1$, the optimum is $k$. If $r$ source leaves are omitted
and the center has value $t\ge0$, feasibility gives
\[
 \cD_1(u)\le(k-r)(t+1)-2kt=k-r-(k+r)t\le k-r.
\]
The other leaves contribute nonpositively. Error at most one
requires $r\le1$. Both cases require $\Omega(\tau)$ entries.
\end{proof}
\subsubsection{Discovery and the common potential}\label{sec:discovery}

We first choose the parameters in~\eqref{idea:budget}. The role of
$\lambda$ is to make a scan pay for itself even after accounting for
the lower bound on the new barrier. The role of $Q$ is to bound the
size of the graph throughout a threshold call. These choices work
for every fixed $p>1$.
Fix a threshold $F\ge0$ and tolerance $e\in(0,1]$.

Choose a fixed integer $d_p>p+2$. Let $K_p\ge2048$ be a fixed
power of two, sufficiently large for the scalar and dual bound
constants in Sections~\ref{sec:engine} and~\ref{sec:duality-proof}.
These constants depend only on $p$. Set
\begin{align}\label{eq:parameters}
 \mathcal L&=128+\left\lceil\log_2\frac{K_p(\tau+2)^{d_p}}{e}\right\rceil,
 &\lambda&=2^{40}\mathcal L,&Q&=2^{16}\lambda\tau,\nonumber\\
 \alpha&=(2^{16}\mathcal L)^{-1},
 &c_v&=\min\{d_v,16Q\},&B_0&=K_pQ^3.
\end{align}
In particular $\log(16Q+1)\le\mathcal L$.
Choose $\chi_Q=Q^{o(1)}$ large enough to absorb the approximation
factor and the subpolynomial overheads of Lemma~\ref{eng:affine},
including the number of copies of each edge.
Set $q=2^{-24}/(K_p\lambda\chi_Q)$. Define
$\sigma=\min\{p,2\}$ and $\theta=\sigma-1>0$.
Let $S_p$ be a fixed constant at least $8\max\{1,p-1\}$,
put $C_p=2^{10}S_p$, and take $K_p\ge C_p$.
Set $\epsilon_{\tr}$ equal to
\begin{equation}\label{eq:step-parameters}
 \min\left\{\frac1{128(1+p)},
        \left(\frac{q}{2^{12}C_p}\right)^{1/\theta}\right\},
 \qquad \Gamma=q\epsilon_{\tr}/16.
\end{equation}
We fix $\chi_Q$ before optimization begins. For the accuracy
regime of Theorem~\ref{thm:main}, $Q=\tau\polylog\tau$ and
$q^{-1},\epsilon_{\tr}^{-1},\Gamma^{-1}
 =\tau^{o_{p,C}(1)}$. In particular the H\"older exponent
$\theta=p-1$ when $1<p<2$ costs only a fixed power of the
overhead of the cycle data structure.

Edge flows lie in $(-B_0,B_0)$ and use the symmetric barrier
\begin{equation}\label{eq:edge-barrier}
 \psi_{\ed}(f)=
 \frac{(B_0-f)^{-\alpha}+(B_0+f)^{-\alpha}-2B_0^{-\alpha}}{\alpha}.
\end{equation}
For an absorption variable $-1<a<c$, define
\begin{align}
 E_c(a)&=\frac{(c-a)^{-\alpha}-c^{-\alpha}
                         +(1+a)^{-\alpha}-1}{\alpha},\label{eq:expanded-barrier}\\
 C_c(a)&=\frac{c\big((1-a/c)^{-\alpha}-1\big)
                         +(1+a)^{-\alpha}-1}{\alpha}.\label{eq:frontier-barrier}
\end{align}
Expanded vertices use $E_c$, whereas frontier vertices use
$\lambda C_c$. Define
\begin{equation}\label{eq:potential}
 \Psi=\sum_{e\in E(H)}\psi_{\ed}(f_e)
       +\sum_{v\in H}E_{c_v}(a_v)
       +\lambda\sum_{v\in U}C_{c_v}(a_v),\qquad
 \Phi=Q\log(J-F)+\Psi.
\end{equation}
We analyze the logarithm only when $J>F$. The algorithm always
tests the cost before using the gap.

The upper term of $C_c$ is normalized by capacity. Its derivative is
\begin{equation}\label{eq:frontier-derivative}
 C_c'(a)=A_c(a)-B(a),\quad
 A_c(a)=(1-a/c)^{-1-\alpha},\quad B(a)=(1+a)^{-1-\alpha}.
\end{equation}
In particular $C_c'(0)=0$. The barrier is strictly convex, so
$C_c(a)\ge C_c(0)=0$. The edge barrier is also nonnegative.
All three normalized barriers vanish at zero. This ensures that
adding a zero-flow edge or a zero-absorption nonsource vertex changes
neither $J$ nor $\Phi$.

\begin{lemma}[Decrease at expansion]\label{lem:switch-credit}
For $c\ge1$ and $c/2\le a<c$, replacing $\lambda C_c(a)$ by $E_c(a)$
decreases $\Phi$ by at least $\lambda c/8$ without changing the flow,
source, capacity, objective, or gap.
\end{lemma}
\begin{proof}
For $a\ge0$,
\[
 C_c(a)-E_c(a)=
 \frac{(c-c^{-\alpha})\big((1-a/c)^{-\alpha}-1\big)}{\alpha}\ge0.
\]
The inequality $e^t\ge1+t$ gives
\[
 C_c(a)\ge-c\log(1-a/c)-\log(1+a).
\]
The right side is increasing for $a\ge0$. At $a=c/2$ it is
$c\log2-\log(1+c/2)\ge c\log(4/3)$, because
$\log(1+c/2)/c$ is decreasing for $c\ge1$ and equals $\log(3/2)$
at $c=1$. Hence the decrease is at least
$(\lambda-1)c\log(4/3)\ge\lambda c/8$.
\end{proof}

An initial exploration produces a strictly feasible state at cost
$O(\tau\polylog n)$. A newly encountered vertex of large
degree can provide enough absorption capacity without having its
adjacency list read.

\begin{lemma}[Finding enough capacity locally]\label{lem:scout}
In $O(\tau\polylog n)$ work one can read original rows of total volume
$R_0<2\tau$ and obtain either the entire graph, or a partition of the
represented vertices into connected sets $S_i$ with
\[
 C_i:=\sum_{v\in S_i}c_v\ge2D_i,
 \qquad D_i:=\sum_{v\in S_i}\Delta_v\ge1.
\]
Each set has a known spanning tree, and all sources belong to
these sets. Every row read by this procedure has $c_v=d_v$.
If the entire graph is returned without these inequalities, its
volume is less than $2\tau$.
\end{lemma}
\begin{proof}
Create a singleton cluster at every source vertex, query its degree,
and place it in that cluster's unread queue. A cluster maintains its
source mass $D$, total known capped capacity $C$, read volume $W$,
and a concatenable queue of its unread vertices. A cluster is active
when $C<2D$. Only an active cluster starts reading a row.

If $v$ is selected, its cap is already included in $C$. A truncated
cap would give $C\ge16Q>2\tau\ge2D$, contradicting activity. Thus
$c_v=d_v$. The invariant $W<2D$ is preserved because, just before
the scan, $W+d_v\le C<2D$. Charge this full degree before scanning.
A new neighbor is assigned to the cluster after one degree query and
is added to its unread queue. If the neighbor belongs to another
cluster, merge the clusters, add their source masses, capacities, and read volumes, and
concatenate their queues. All sources were assigned initially,
so a newly assigned vertex has source zero. Finishing an already
started row remains affordable even if a newly encountered degree is
large. The invariant $W<2D$ also survives every merge.

If an active cluster has an empty unread queue, all of its rows are
read and it is a full connected component. Since $G$ is connected,
this is the entire graph, of volume $W<2D=2\tau$.
Otherwise exploration stops once every cluster satisfies $C_i\ge2D_i$.
Summing the read-volume invariant over the disjoint clusters gives
$R_0<2\tau$. There are at most $\tau$ initial vertices and one new
vertex per scanned incidence. Dictionaries, disjoint sets, queue
concatenations, and witnessed spanning-tree edges thus take the
claimed work. Stale active-queue entries are created only by these
events and have the same bound.
\end{proof}

\begin{lemma}[Initialization]\label{lem:initialization}
The explored graph of Lemma~\ref{lem:scout} supports a flow and
absorption vector satisfying $\mathsf Bf+a=\Delta$, with
$-1<a_v<c_v$, $|f_e|\le\tau$, and
\begin{equation}\label{eq:initial-bank}
 J_0\le(\tau+2)^{d_p},\qquad \Psi_0\le4\lambda\tau.
\end{equation}
In every component satisfying $C_i\ge2D_i$, all initial absorptions
lie in $[0,c_v/2]$.
The initial pair is also feasible for the original problem.
\end{lemma}
\begin{proof}
In a component with $C_i\ge2D_i$, set $a_v=D_i c_v/C_i$ and route
$\Delta-a$ on its known spanning tree. Each tree flow is the
net demand on one side of its cut, so its magnitude is at most $D_i$.
All absorptions are positive and at most half capacity.
For $0\le a\le c/2$, convexity of $(1-t)^{-\alpha}-1$ on
$[0,1/2]$, together with its secant, gives
\[
 C_c(a)\le\frac{2(2^\alpha-1)}{\alpha}\,a\le3a.
\]
The lower-slack term is nonpositive here, and $E_c\le C_c$.
Consequently the absorption barriers sum to at most $3\lambda\tau$.
The edge barriers sum to less than one by $|f_e|\le\tau$,
the $O(\tau)$ initial edges, and $B_0\ge2048Q^3$.
Also $J_0\le(2/p)\tau^{p+1}\le(\tau+2)^{d_p}$.

If the full graph was returned, use $c=d$ and
$a_v=\tau d_v/\vol(G)<d_v$, and route on a spanning tree.
The integer gap $\vol(G)-\tau\ge1$ gives upper slack at least
$1/\vol(G)$. The expanded barriers have total $O(\tau\mathcal L)$,
which is absorbed by~\eqref{eq:initial-bank}. There is no frontier.

\end{proof}

During optimization the flow structure reports the true current
coordinate whenever its deviation from the cached value $x_v$ becomes
large in its stored metric. We expand a frontier vertex only on an
actual reported value with $a_v\ge c_v/2$.
First switch its barrier and charge its known original degree.
Then scan its row and insert each new edge and absorption variable
at zero. Old flows do not change while this activation queue is
processed. Each barrier update therefore belongs to a just-reported
coordinate, as required by the flow interface.

At initialization and at each rebuild, work
on the explicit flow arrays. Test the cost criterion, process all
eligible activations on those arrays, and initialize the new structure
once. An initial cache is not treated as a report from a live structure.
If the cost test succeeds, we can stop with expansions pending.
Otherwise we empty the queue before the next cycle query.

\begin{lemma}[Absorption on the remaining frontier]\label{lem:frontier-slack}
Suppose the reporting invariant $L_v|a_v-x_v|\le\epsilon_{\tr}$
holds and every vertex with reported absorption $x_v\ge c_v/2$
has been expanded. Then every remaining frontier vertex satisfies
$a_v<3c_v/4$, even if its absorption has changed since its last report.
\end{lemma}
\begin{proof}
Each remaining vertex has $x_v<c_v/2$, including vertices inserted
with $x_v=0$. Since $x_v>-1$ and $c_v\ge1$, its upper barrier term
satisfies $A_{c_v}(x_v)\ge2^{-1-\alpha}$. Thus its stored length
$\lambda(A_{c_v}(x_v)+B(x_v))$ is at least $1/c_v$.
The reporting guarantee $|a_v-x_v|L_v\le\epsilon_{\tr}$ implies
$|a_v-x_v|<c_v/4$. It suffices to process the queue of reports.
We need never scan the entire frontier.
\end{proof}

\begin{lemma}[A lower barrier bound]\label{lem:barrier-floor}
For $c\ge1$ and $-1<a<c$, $E_c(a)\ge-\log(c+1)$.
\end{lemma}
\begin{proof}
If $a\ge0$, discard the nonnegative upper-slack term and use
$((1+a)^{-\alpha}-1)/\alpha\ge-\log(1+a)$.
If $a<0$, discard the nonnegative lower-slack term. The other term is
$-\int_c^{c-a}t^{-1-\alpha}\,dt\ge-\log((c-a)/c)\ge-\log2$.
Since $c+1\ge2$, both cases imply the claim.
\end{proof}

\begin{lemma}[Joint discovery and iteration budget]\label{lem:joint-bank}
Let $T$ be the number of accepted circulations and $R$ the total charged
original degree, including initialization. Throughout a threshold
attempt,
\begin{equation}\label{eq:joint-bank}
 \frac\Gamma2T+(\lambda/8-\mathcal L)(R-R_0)\le2Q\mathcal L.
\end{equation}
Every expansion has $c_v=d_v$ before its row is read, and
\begin{equation}\label{eq:inventory}
 T\le4Q\mathcal L/\Gamma,\qquad R<Q/2^{34},\qquad
 m\le R,\quad N\le\tau+R.
\end{equation}
In particular the represented graph and its constant-degree port
splitting fit in the fixed budget $Q$.
\end{lemma}
\begin{proof}
First consider a prefix on which expanded capacities equal original
degrees and the represented graph fits in $Q$ records. Each expanded
vertex contributes at worst $-\mathcal L$ to $\Psi$ by
Lemma~\ref{lem:barrier-floor}. All other barrier terms are nonnegative.
The optimization procedure's nonterminal gap exceeds $e/2$, and its final accepted
endpoint still has gap greater than $e/4$. Hence
\[
 \Phi\ge Q\log(e/4)-R\mathcal L.
\]
Combine this with~\eqref{eq:initial-bank}, the accepted decrease
$\Gamma/2$, and Lemma~\ref{lem:switch-credit}. Since the initial gap
is at most $J_0$,
\begin{align*}
 \frac\Gamma2T+(\lambda/8-\mathcal L)(R-R_0)
 &\le Q\log(4J_0/e)+4\lambda\tau+R_0\mathcal L\\
 &\le2Q\mathcal L.
\end{align*}
Here $\log(4J_0/e)\le\mathcal L$ and $4\lambda\tau+R_0\mathcal L\le Q\mathcal L$. Since $\lambda/8-\mathcal L\ge\lambda/16$,
\[
 R-R_0\le32Q\mathcal L/\lambda=Q/2^{35}.
\]
Together with $R_0<2\tau$, this proves the stated bounds on $R,T$.

To justify their use before an unknown row is read, use induction
with the weaker provisional bound $R<Q/2^{20}$.
The represented graph satisfies $m\le R$ and $N\le\tau+R$
because each known edge has a read endpoint and each new nonsource
vertex was found during a scan. Conservation gives $\sum_v a_v=\tau$.
Since every other absorption exceeds $-1$,
\[
 a_v<\tau+N\le2\tau+R.
\]
A truncated cap $c_v=16Q$ cannot meet $a_v\ge c_v/2$ under this
provisional bound. Thus the next selected row has $c_v=d_v$ before
any neighbor query. Switch its already represented sink, charge $d_v$,
and apply the preceding potential inequality to this prefix. The
temporarily pending expanded vertex is counted in the new $R$.
It follows that the new charged total is still below $Q/2^{34}$,
before the star is allocated. Its subsequent zero insertions add no
potential debt. This closes the induction without presupposing that
the next row is small. The same argument applies to activations on
explicit arrays at initialization and rebuilding.
\end{proof}

\begin{lemma}[Barrier weights and slack bounds]\label{lem:range-bank}
At every charged endpoint,
\begin{equation}\label{eq:expanded-weight}
 W_H:=\sum_{v\in H}\big((c_v-a_v)^{-\alpha}+(1+a_v)^{-\alpha}\big)
       \le2R+2\alpha Q\mathcal L<Q/2^{14}.
\end{equation}
Every current or cached interval slack is at least $2^{-\poly(\mathcal L)}$ and at most
$O(B_0+Q)$. All current scales lie in
$[e/(4Q),Q^{O(1)}]$.
\end{lemma}
\begin{proof}
The potential upper bound and $J-F>e/4$ give $\Psi\le2Q\mathcal L$.
The normalized expanded-barrier identity yields
\[
 W_H=\alpha\sum_{v\in H}E_{c_v}(a_v)
                         +\sum_{v\in H}(c_v^{-\alpha}+1)
       \le2\alpha Q\mathcal L+2R,
\]
since frontier and edge barriers are nonnegative.
The constants in~\eqref{eq:parameters} and~\eqref{eq:inventory}
give the last inequality in~\eqref{eq:expanded-weight}.

Adding $\mathcal L$ to each expanded term makes all barrier
contributions nonnegative with total $O(Q\mathcal L)$.
For a frontier coordinate, its normalized formula then gives
\[
 c(1-a/c)^{-\alpha}+(1+a)^{-\alpha}
                      \le c+1+O(\alpha Q\mathcal L/\lambda).
\]
Since $1\le c\le16Q$, its inverse-$\alpha$ slacks are polynomial
in $Q$. The expanded and edge formulas give the same conclusion.
Thus each positive slack is at least $(KQ)^{-1/\alpha}$ for a fixed
constant $K$, giving logarithmic range $O(\mathcal L\log Q)$.
Caches are actual earlier states, so the same range applies to them.
The flow box bounds $J$ polynomially in $Q$. The bounds on the scale
follow from $F\ge0$ and $J-F>e/4$. The segment estimates in
Section~\ref{sec:engine} retain these bounds with constant slack reserves.
\end{proof}

Notice that~\eqref{eq:expanded-weight} sums only expanded vertices.
There is no bound on $\lambda\sum_{v\in U}c_v$, and the proof does not need one.
The truncation argument will use conservation to avoid this sum.
\subsubsection{The dynamic graph tools}\label{sec:tools-proof}

The cycle hierarchy of~\cite{KMPS26,KMPG24} was designed for a single
gradient. To handle $g_0+t g_1$ we need the same candidate cycles to
work for all $t$. We prove this first. We then explain how to handle
high degrees, preserve the reporting guarantee as the graph changes,
and recover vertex potentials when a cycle search fails.

\begin{proof}[Proof of Lemma~\ref{eng:affine}]
Fix an arbitrary gradient $h$. In each local graph $H$ of the
construction in~\cite[Lemma~3.23]{KMPS26}, take a
minimum spanning forest using lengths alone and include both orientations
of every fundamental cycle. For an off-forest edge $e$, its forest
path contains at most $|V(H)|-1$ edges, each of length at most $L_e$.
Decomposing any circulation $d$ into these fundamental cycles gives
total decomposed length at most $|V(H)|\norm{Ld}_1$, while the
gradient numerators sum exactly to $h^\top d$. If this sum is
negative, one oriented cycle has ratio at most
$h^\top d/(|V(H)|\norm{Ld}_1)$. The forest and this list do not
depend on $h$.

The hierarchy of \cite[Theorems~3.24 and~4.5]{KMPS26} combines these local cycles, its
forest cycles, spanner-embedding cycles, and fundamental cycles in
the small top graph. Neighborhoods, forests and embeddings depend
only on the graph, lengths, and their history. Thus the same
structural family gives its approximation guarantee for every $h$.
Gradient maintenance consists of signed path sums and vertex-potential
shifts \cite[Lemma~4.3]{KMPS26}. Perform these linear operations
separately on $g_0,g_1$.
The numerator of candidate $C$ is consequently $A_C+tB_C$, where
$A_C=g_0^\top c_C$ and $B_C=g_1^\top c_C$.

Store the two lines $\pm(A_C+tB_C)/D_C$. A line $at+b$ is the
support query of the planar point $(a,b)$ in direction $(t,1)$.
The fully dynamic planar convex hull of \cite{OVL81} therefore
supports line insertion and deletion in $O(\log^2 Q)$ operations
and minimum queries in $O(\log Q)$ operations. Equal points retain
multiplicities and a current candidate identifier. Both orientations
are necessary since the sign can change with $t$. Candidates with
zero assigned length have zero original projection and zero numerator
and can be omitted. Positive self-loop candidates are retained.

After a local update we replace the lines of just the candidates
changed by the construction in~\cite[Theorem~4.5]{KMPS26}. The small top-graph list can be
materialized after that update as well. Maintaining two numerator
coefficients and a hull multiplies this work by a polylogarithmic
factor, absorbed into $\chi_Q^{O(1)}$. If the minimum line is greater
than $-q$, the uniform approximation guarantee implies
$\mathcal R(g_0+tg_1)>-\chi_Qq$, giving
\eqref{eng:stored-failure} by changing the sign of $d$.

The defining core lengths dominate their lifted path lengths
\cite[Definition~3.11]{KMPS26}. Composing this inequality through
the hierarchy shows that $D_C$ bounds the lifted walk length before
cancellation.
For an accepted candidate take
$\eta_* =\Gamma/[-(A_C+tB_C)]$. Its copied variation is at most
$\eta_*D_C\le\Gamma/q$. Applying this amplitude to every copied segment preserves conservation. The reporting procedure of~\cite[Section~5]{KMPS26}, with the
tolerance in Lemma~\ref{tool:reports} below, bounds the number of
reports even when different copies cancel in the original graph. A change of $t$
changes neither lengths nor report references. This proves the
extension, including its flow operations.
\end{proof}

\stitle{Representing high-degree vertices.}
The cycle structure uses bounded-degree graphs. A chain of ports
allows new incidences to be appended without changing the current
flow. The helper edges must have positive length. Let $L_{\min}>0$
be a lower bound on the lengths throughout a threshold computation,
as provided by the range estimate in Section~\ref{sec:engine}.

\Needspace{9\baselineskip}
\begin{lemma}[Append-only ports]\label{tool:helpers}
There is a degree-three representation supporting every zero-flow
insertion with $O(1)$ zero-flow port and helper insertions per logical
incidence. For a fixed helper length
\[
 \frac{L_{\min}}{32Q}\leq\zeta_h\leq
 \frac{L_{\min}}{16Q},
\]
each logical circulation $z$ has a unique helper lift $z'$ satisfying
\begin{equation}\label{tool:helper-norm}
 \norm{Lz}_1\leq\norm{L'z'}_1
       \leq\frac98\norm{Lz}_1,
 \qquad (g_0'+t g_1')^Tz'=(g_0+t g_1)^Tz.
\end{equation}
\end{lemma}
\begin{proof}
Replace each logical vertex, including ground, by a chain of ports,
with at most one logical incidence at each port. Put its demand at
the first port and zero demand at every other port. Helpers join
successive ports, and have zero gradient and cost. Appending a new
incidence at the last port adds a zero-flow port and helper. The old
conservation equations do not change. Initial helper flows are the
prefix imbalances of the supplied logical flow.

For a circulation, each helper flow is the signed sum of the logical
incidences on one side of that helper. The chain has fewer than $Q$
ports. Counting both endpoints of a logical edge gives
$\sum_h|z'_h|\leq2Q\sum_e|z_e|$. Multiplying by $\zeta_h$ proves
\eqref{tool:helper-norm}, since $L_e\geq L_{\min}$. Helpers form
trees, so they support no nonzero helper-only circulation, and their
lift is unique. They contribute zero gradient work and curvature.
Each initial or current helper flow is an integer sum of logical
flows and is bounded by $O(QB_0)$, with the sink and source bounds
included in the constant. This proves the magnitude bound.
\end{proof}

Only reports on original absorption coordinates authorize expansions.
The added edges have zero gradient and fixed length. Their movement
and reports are included in the same represented-walk account.
The factor $9/8$ transfers a failed query back to the augmented graph
on which we recover potentials.

\begin{lemma}[Reports under changes of representation]\label{tool:reports}
As copies of an edge are created and retired, we can keep the last
reported value of the original edge unchanged. Maintaining the
reference values and detecting changes takes additional work at most
\[
 \chi_Q^{O(1)}\left(Q+U+T+
                  \frac{T\Gamma}{\epsilon_{\rm tr}q}\right),
\]
where $U$ counts the already charged structural updates. An attribute
update still uses only a genuine cycle-application report or a fresh
initialization on explicit arrays.
\end{lemma}
\begin{proof}
Fix a uniform integer $K=\chi_Q^{O(1)}$ bounding the number of live
occurrences of one logical edge, including their signed orientations.
Represent its flow as $f_e=b_e^{\mathrm{base}}+\sum_i\xi_{e,i}$. Its base is a
persistent extra reporting component. Keep component references so
that the original last-report cache satisfies
\begin{equation}\label{tool:reference-components}
 f_e-x_e=(b_e^{\mathrm{base}}-b_e^{\mathrm{base,ref}})+
       \sum_{i\ \mathrm{live}}
              (\xi_{e,i}-\xi_{e,i}^{\mathrm{ref}}).
\end{equation}
Use detector threshold
$\theta_{\rm det}=\epsilon_{\rm tr}/(K+1)$ in the weighted deviation of each
component. The live-copy detectors use the path-deviation searches
of the copied forests in \cite[Section~5]{KMPS26}, with this smaller
tolerance. The base is tested by a point comparison whenever it
changes.

A new copy has both increments zero. At retirement, transfer its
current increment to $b_e^{\mathrm{base}}$ and its reference increment to
$b_e^{\mathrm{base,ref}}$, then remove it. Test the resulting base and
set a persistent pending flag if its weighted deviation reaches
$\theta_{\rm det}$. A live detector crossing sets the same flag. Once flagged,
the edge's live detectors can be suspended until its report, avoiding
repeated detections. Changing their $K$ records costs only
$\chi_Q^{O(1)}$. Transfers never clear the flag.

Updating the representation changes neither $f_e$ nor $x_e$. Therefore a
pending flag created between cycle applications does not invalidate
the previously valid logical bound
$|f_e-x_e|L_e\leq\epsilon_{\rm tr}$. In the next accepted application,
retain the old metrics throughout the copied update and unite all
pending edges with the newly triggered ones. At its endpoint return
their actual logical values. For each reported edge reset the base
and every live-copy reference together, set $x_e=f_e$, and reenable
its detectors. This costs $K$ getters and point updates per original
report. An unflagged edge has all $K+1$ component deviations smaller
than $\theta_{\rm det}$, so \eqref{tool:reference-components} gives the required
logical invariant. A flagged edge has zero logical deviation after
its endpoint report. Thus the invariant holds before every new
circulation application. During an application we use the movement
bound of Lemma~\ref{eng:descent}. No attribute
is refreshed at the time of a structural pending flag. If the
cycle search terminates first, the unchanged logical bound suffices
for its terminal dual bound, without reporting or resetting that
flag. A rebuild materializes all flows and initializes
new references in its usual explicit-array order.

It remains to pay for reports, including flags caused by retirement.
Between two genuine original reports, $L_e$ is fixed and all component
deviations start at zero. A live threshold crossing requires weighted
copied variation at least $\theta_{\rm det}$. A base crossing has the same
property because the base deviation is a signed sum of increments retired
since that report, and its absolute value is bounded by their total
copied variation. Structural transfers create no variation. The
first flag is therefore charged to at least $\theta_{\rm det}$ variation.
Later flags are suppressed until the genuine report resets all
components. These charging intervals are disjoint, and rebuilds
can only truncate them. Total weighted copied variation is at most
$T\Gamma/q$, so the number of additional flags is at most
$(K+1)T\Gamma/(\epsilon_{\rm tr}q)$. The $K$-record processing per flag
and the point work per structural event are absorbed by the displayed
bound. This proves detection as well as preservation of the reference
identity.
\end{proof}

\begin{lemma}[From circulation bounds to potentials]\label{tool:difference}
Let $\mathsf A$ be an augmented incidence matrix with at most $Q$
vertex and edge records. Suppose
$|g^\top d|\le\rho\|Ld\|_1$ for every $d\in\ker\mathsf A$,
where $\rho>0$ and $L_i>0$. If the magnitudes of $g$, $L$,
$L^{-1}$, and $\rho^{-1}$ are at most $2^{\polylog Q}$, one can
find vertex potentials $y$, with the ground potential fixed to zero,
satisfying
\[
 |g-\mathsf A^\top y|\le(17/16)\rho L
\]
in $Q\polylog Q$ arithmetic operations.
\end{lemma}
\begin{proof}
For each column $\mathbf e_u-\mathbf e_v$, use the inequalities
$y_u\le y_v+g_i+\rho L_i$ and
$y_v\le y_u-g_i+\rho L_i$. Every directed cycle has nonnegative
weight by the assumed circulation bound.
Set $h=\rho\min_i L_i/16$ and replace a constraint weight $w$
by the integer $\lceil w/h\rceil$. This only increases each
weight, so it preserves the absence of negative cycles. The
integer magnitudes have logarithm $\polylog Q$.
Add a supersource with a zero-weight arc to each vertex and compute
shortest-path labels in $Q\polylog Q$ time using~\cite[Theorem~1.1]{HJS26}.
Subtract the ground label and multiply by $h$. Each original
inequality is relaxed by at most $h\le\rho L_i/16$, as required.
\end{proof}
\subsubsection{Optimization on the growing graph}\label{sec:engine}

The cost and its gradient depend on every edge flow. To avoid
recomputing them after a circulation, we keep a tangent to each
edge cost at the last reported flow. We first bound the error of a
single tangent. We then use that bound to maintain the cost, prove
descent, and decide when to recompute all tangents.

Write $\sigma=\min\{p,2\}$ and $\theta=\sigma-1$. Here $\sigma=2$
and $\theta=1$. Section~\ref{sec:subquadratic-proof} verifies the
single-edge estimates for $1<p<2$, so we keep $\sigma$ and $\theta$
explicit in the bounds that follow.

Write $z=(f,a)$ and $\mathsf A=[\mathsf B\ I]$, so that feasibility means
$\mathsf A z=\Delta$. Each absorption variable is the flow on an edge to ground.
We omit the ground row. Throughout one threshold
run, $F,Q$, the interval endpoints, and the normalization of each barrier
are fixed. Let $b_i$ denote the current barrier of coordinate $i$, and put
\begin{equation}\label{eng:potential}
 J(f)=\frac1p\sum_e |f_e|^p,\qquad G=J-F,\qquad
 \mu=\frac GQ,\qquad \Phi(z)=Q\log G+\Psi(z),\quad
 \Psi(z)=\sum_i b_i(z_i).
\end{equation}
We use this potential only when $G>0$. A zero-flow insertion contributes
zero to both $J$ and its normalized barrier. A frontier-barrier switch
leaves $z,J$ and $\mu$ unchanged and decreases $\Phi$.
Write $\varphi_p(t)=j'(t)=\operatorname{sgn}(t)|t|^{p-1}$. The gradient of $\Phi$ is
$\nabla\Phi=(\varphi_p(f)/\mu+b'_{\rm edge}(f),\,b'_{\rm sink}(a))$.

For the scalar estimates let $x,d\in\R$, $\mu>0$, and $p>1$, and write
\[
 \sigma=\min\{p,2\},\qquad \theta=\min\{p-1,1\}=\sigma-1,\qquad
 S_p\ge8\max\{1,p-1\}.
\]
Here $S_p$ is the fixed constant chosen in Section~\ref{sec:discovery}.
We measure the size of a step at flow $x$ and scale $\mu$ using
\begin{equation}\label{eng:scalar-metric}
 k_p(x,\mu)=\mu^{-1/p}
       \left(1+\frac{|x|}{\mu^{1/p}}\right)^{(p-2)/2}
       =\mu^{-1/2}(|x|+\mu^{1/p})^{(p-2)/2}.
\end{equation}
For $p=4$ this is $|x|/\sqrt\mu+\mu^{-1/4}$. At $p=2$ it is
the constant $\mu^{-1/2}$. All constants below depend on the fixed
$p$, and no uniform statement as $p$ approaches one is required.

\begin{lemma}[Metric stability]\label{eng:metric-stability}
Let $|d|k_p(x,\mu)\le u<1$, $s=\mu^{1/p}$ and $b=(p-2)/2$.
Then
\[
 \frac{|d|}{s+|x|}\le u(1+|x|/s)^{-p/2}\le u,
 \qquad
 \frac{k_p(x+d,\mu)}{k_p(x,\mu)}
 \in\bigl[\min\{(1-u)^b,(1+u)^b\},
           \max\{(1-u)^b,(1+u)^b\}\bigr].
\]
The latter ratio is in $[1/2,2]$ if $u\le1/[16(1+p)]$.
If $\mu_1/\mu_2\in[1/2,2]$, then
$k_p(x,\mu_1)/k_p(x,\mu_2)\in[1/2,2]$ as well.
\end{lemma}

\begin{proof}
Divide $|d|\le us(1+|x|/s)^{-b}$ by $s+|x|$ and use
$b+1=p/2$. The triangle inequality places
$(s+|x+d|)/(s+|x|)$ in $[1-u,1+u]$, proving the metric comparison.
For the scale comparison, with $t=|x|/\mu^{1/p}$, differentiation gives
\[
 \frac{\partial\log k_p(x,\mu)}{\partial\log\mu}
       =-\frac{1+bt/(1+t)}p.
\]
This lies between $-1/p$ and $-1/2$ and has absolute value at most
one. Integration over the factor-two scale interval completes the proof.
\end{proof}

Write
$R_p(y,x)=j(y)-j(x)-\varphi_p(x)(y-x)$ for the nonnegative
Bregman remainder of $j$.

\begin{lemma}[Scalar derivative and remainder]\label{eng:scalar-control}
If $0<u\le1/16$ and $|d|k_p(x,\mu)\le u$, then
\begin{align}
 |\varphi_p(x+d)-\varphi_p(x)|/\mu
       &\le S_pu^\theta k_p(x,\mu),\label{eng:scalar-gradient}\\
 0\le R_p(x+d,x)&\le S_p\mu u^\sigma.\label{eng:scalar-remainder}
\end{align}
\end{lemma}

\begin{proof}
Rescale $x=\mu^{1/p}y$ and $d=\mu^{1/p}v$. It suffices to
consider $\mu=1$ and $|v|(1+|y|)^{(p-2)/2}\le u$.
If $p\ge2$, then $|v|\le u\le1$ and
$\varphi_p'(t)=(p-1)|t|^{p-2}$ is bounded along the segment by
$(p-1)(1+|y|)^{p-2}$. Consequently the derivative difference is at
most $(p-1)u(1+|y|)^{(p-2)/2}$, and integration gives
$R_p(y+v,y)\le(p-1)u^2/2$.

The case $1<p<2$ is proved in Section~\ref{sec:subquadratic-proof}
by using H\"older continuity near zero.
\end{proof}

We next combine this edge estimate with the absorption and edge
barriers. Each interval barrier is a sum of normalized terms
$w(s^{-\alpha}-s_0^{-\alpha})/\alpha$, where $s$ is an affine
slack. Use its actual weighted length
\begin{equation}\label{eng:barrier-metric}
 \ell_i(u)=\sum_{s\text{ at }i}w_s s(u)^{-1-\alpha}.
\end{equation}
Here $w_s\ge1$. The frontier's upper coefficient in absolute-slack
notation is $\lambda c^{1+\alpha}$.
Our fixed parameters ensure $\alpha\le1/4$ and $s^\alpha\le2$
for every possible slack. Thus
\begin{equation}\label{eng:weighted-calculus}
 |b_i'|\le\ell_i,\qquad b_i''\le3\ell_i^2,\qquad
 \ell_i s\ge\tfrac12\quad\text{for every slack }s.
\end{equation}
For the second inequality, each Hessian term is at most
$2(1+\alpha)$ times the square of its metric term.

Between rebuilds, keep a fixed reference scale $\bar\mu$.
We call this interval of updates an epoch. At the last reported
value $x_i$, we set
\begin{equation}\label{eng:stored-lengths}
 L_i=\begin{cases}
 k_p(x_i,\bar\mu)+\ell_i(x_i),&i\text{ a graph edge},\\
 \ell_i(x_i),&i\text{ an absorption edge}.
 \end{cases}
\end{equation}
The helper lengths in Lemma~\ref{tool:helpers} stay fixed. For
convenience, recall $C_p=2^{10}S_p$ and write
$\epsilon=\epsilon_{\rm tr}$ for the reporting tolerance in
\eqref{eq:step-parameters}. Thus
\begin{equation}\label{eng:step-parameters}
 \epsilon=\min\left\{\frac1{128(1+p)},
       \left(\frac{q}{2^{12}C_p}\right)^{1/\theta}\right\},
 \qquad \Gamma=q\epsilon/16.
\end{equation}
In particular,
$C_p\epsilon^\theta\le q/2^{12}$ and
$C_p\epsilon^\sigma\le q\epsilon/2^{12}$.
For fixed $p$ these choices preserve
$\epsilon^{-1},\Gamma^{-1}=Q^{o(1)}$.

\begin{lemma}[Maintaining the cost by tangents]\label{eng:tracker}
The reported-coordinate interface can be augmented within
$\chi_Q^{O(1)}$ work per report or cycle application to maintain
\begin{equation}\label{eng:cost-interval}
 J_L\le J\le J_U,\qquad
 J_U-J_L\le C_pm\bar\mu\epsilon^\sigma.
\end{equation}
If $\mu/\bar\mu\in[1/2,2]$ and
$\widehat\mu=((J_L+J_U)/2-F)/Q$, then
\begin{equation}\label{eng:normalizer-accuracy}
 \left|\frac{\widehat\mu}{\mu}-1\right|
       \le C_p\epsilon^\sigma.
\end{equation}
The tangent sum and $J$ are unchanged by a zero-flow insertion.
Its edge-count error allowance is refreshed in constant time.
\end{lemma}

\begin{proof}
The exact tangent at an edge cache is
$h_x(f)=j(x)+\varphi_p(x)(f-x)$. The report invariant
$|f-x|L\le\epsilon$ and Lemma~\ref{eng:scalar-control} give
\[
 H_{\rm tan}:=\sum_e h_{x_e}(f_e)\le J
       \le H_{\rm tan}+S_pm\bar\mu\epsilon^\sigma.
\]
Store $v_e=j(x_e)$, $b_e=\varphi_p(x_e)$, and
$c_e=v_e-b_ex_e$. Then $H_{\rm tan}=\sum_e(b_ef_e+c_e)$.

Maintain $C=\sum_e b_ef_e$ and $O=\sum_e c_e$.
A path augmentation changes $C$ by its amplitude times the signed
path sum of cost labels $b_e$. At a report with exact current $y$,
replace the labels and perform
\[
 C\gets C+(b_e^{\rm new}-b_e^{\rm old})y,\qquad
 O\gets O+c_e^{\rm new}-c_e^{\rm old}.
\]
We also update the cost label on each copy of this edge. There are
at most $\chi_Q^{O(1)}$ copies by Section~\ref{sec:tools-proof}. These operations
maintain $H_{\rm tan}=C+O$. This extends the fixed-cost interface
to the reported tangent labels. The remainder is bounded at the current state, so it does
not accumulate over updates.
New edges enter at zero flow with $v_e=b_e=c_e=0$.

Take $J_L=H_{\rm tan}$ and
$J_U=H_{\rm tan}+C_pm\bar\mu\epsilon^\sigma$.
The remainder bound gives \eqref{eng:cost-interval}. Divide its
midpoint error by $G=Q\mu$, use $m\le Q$ and $\bar\mu/\mu\le2$,
and obtain \eqref{eng:normalizer-accuracy}.
\end{proof}

At a report set $g_{0,i}=b_i'(x_i)$ and
$g_{1,e}=\varphi_p(x_e)$ on graph edges, with $g_{1,v}=0$ on absorption edges.
Only the reported coordinate's labels change.

We now bound the progress of one update. Query Lemma~\ref{eng:affine}
at $t=1/\widehat\mu$, with stored
gradient $\widehat g=g_0+g_1/\widehat\mu$. Only this scalar changes
globally. We recompute derivatives and lengths only at reports and
rebuilds.

\begin{lemma}[Accepted steps]\label{eng:descent}
Suppose $\mu/\bar\mu\in[1/2,2]$, the report invariant holds,
and an accepted increment $d$ has copied variation at most
$\Gamma/q$ and stored work in $[-\Gamma,-0.99\Gamma]$.
The entire segment $z+ud$, $0\le u\le1$, is strictly feasible,
its ending gap is positive, and
\begin{equation}\label{eng:descent-clock}
 \Phi(z+d)-\Phi(z)\le-\Gamma/2,\qquad
 \left|\log\frac{\mu(z+d)}{\mu(z)}\right|
       \le\frac{6\Gamma}{qQ}.
\end{equation}
\end{lemma}

\begin{proof}
Put $W=\norm{Ld}_1\le\Gamma/q=\epsilon/16$.
Every point of the segment is within $(\epsilon+W)/L_i$ of its
cache. Equation~\eqref{eng:weighted-calculus} bounds the relative
change of every slack by $2(\epsilon+W)<3\epsilon$. This proves
strict feasibility and bounds the barrier Taylor remainder by $6W^2$.

For a graph edge let $w_i=L_i|d_i|$.
Lemma~\ref{eng:metric-stability} implies
$k_p(f_i,\bar\mu)\le2k_p(x_i,\bar\mu)\le2L_i$.
Applying Lemma~\ref{eng:scalar-control} at the current flow with
radius $2w_i$ and using $\bar\mu/\mu\le2$ gives
\[
 R_p(f_i+d_i,f_i)\le S_p\bar\mu(2w_i)^\sigma
                         \le8S_p\mu w_i^\sigma.
\]
Since $\sigma>1$,
$\sum_iw_i^\sigma\le(\sum_iw_i)^\sigma=W^\sigma$.
Together with $W^2\le W^\sigma$, this gives
\begin{equation}\label{eng:remainder}
 R_J/\mu+R_\Psi\le C_pW^\sigma,\qquad
 C_pW^\sigma\le\Gamma/2^{12}.
\end{equation}
The last inequality uses $\sigma-1=\theta$ and
\eqref{eng:step-parameters}. This remainder estimate avoids
a nonexistent bounded Hessian at zero for $p<2$.

Let $\beta=\widehat\mu/\mu-1$. Scalar derivative control, weighted
barrier stability and the report invariant give the exact identity
\begin{equation}\label{eng:directional-rewrite}
 \nabla\Phi=(1+\beta)\widehat g+e-\beta g_0,\qquad
 |e_i|\le C_p\epsilon^\theta L_i,\quad |g_{0,i}|\le2L_i.
\end{equation}
For the edge part, the derivative estimate contributes at most
$2S_p\epsilon^\theta k_p(x_i,\bar\mu)$.
The barrier error is at most $8\epsilon L_i\le8\epsilon^\theta L_i$.
Together these estimates give the stated bound.
Since $|\widehat g^\top d|\le\Gamma$,
\begin{equation}\label{eng:directional-error}
 |(\nabla\Phi-\widehat g)^\top d|
 \le C_p\epsilon^\theta W
       +C_p\epsilon^\sigma(\Gamma+2W)<\Gamma/16.
\end{equation}
No coordinatewise bound on $\beta g_1/\widehat\mu$ is needed.

We must check that the new gap is positive before taking its
logarithm. The bound $|\nabla\Psi^\top d|\le2W$ and the same
remainder estimate give
\[
 \frac{|G(z+d)-G(z)|}{G(z)}
 \le\frac{\Gamma+\Gamma/16+2W+C_pW^\sigma}{Q}
 \le\frac{3\Gamma}{qQ}<\frac12.
\]
Thus the ending gap is positive. The inequality $\log(1+u)\le u$
is now applicable and yields
\begin{equation}\label{eng:taylor}
 \Phi(z+d)-\Phi(z)\le\ip{\nabla\Phi(z)}{d}+C_pW^\sigma.
\end{equation}
Combine the accepted work with
\eqref{eng:directional-error} and \eqref{eng:remainder}
to prove the decrease. Finally $|\log(1+u)|\le2|u|$ for
$|u|\le1/2$ gives the clock.
\end{proof}

Use the internal stopping test $J_U\le F+3e/4$.
If it fails, then
\begin{equation}\label{eng:gap-floor}
 G>\frac{3e}{4(1+2C_p\epsilon^\sigma)}>e/2,
\end{equation}
because $J_U-J\le2C_pG\epsilon^\sigma$.
The last accepted endpoint still has gap greater than $e/4$.
At an epoch start, materialize the flow, test $J\le F+e$,
and otherwise set $\bar\mu=(J-F)/Q$. In particular,
\begin{equation}\label{eng:epoch-reference}
 0.99\le\bar\mu/\mu_{\rm start}\le1.01.
\end{equation}

Keep the epoch while
$3\bar\mu/4\le\widehat\mu\le3\bar\mu/2$.
The normalizer error is smaller than $1/1000$.
A step therefore starts with $\mu/\bar\mu\in[0.74,1.51]$,
and its relative gap change is less than $1/64$.
It ends inside $[1/2,2]$, closing the valid-epoch induction.
A lower trigger implies
$\mu_{\rm end}/\mu_{\rm start}<505/666<4/5$, and an upper
trigger implies $\mu_{\rm end}/\mu_{\rm start}>1485/1001>5/4$.
Thus each scale rebuild requires at least
$\log(5/4)>1/5$ absolute true log-scale movement. Over $T$ steps
the number of epochs is at most
\begin{equation}\label{eng:epochs}
 1+30T\Gamma/(qQ).
\end{equation}
This argument allows oscillating $\mu$.
Inserting a zero-flow edge or switching a barrier leaves $\mu$
unchanged. An insertion can affect $\widehat\mu$ through the error
allowance in~\eqref{eng:cost-interval}. We update the allowance in
constant time using the new edge count. The old interval is also valid at this unchanged
objective state, but subsequent objective updates use the new count.
Both intervals retain \eqref{eng:normalizer-accuracy}.
Consequently such changes cannot
trigger a scale rebuild without the same true log-scale movement.

Each full extraction and initialization costs $Q\chi_Q^{O(1)}$,
so \eqref{eng:epochs} pays scale rebuilds within
$(Q+T)\chi_Q^{O(1)}$. The reporter pays
$\chi_Q^{O(1)}T\Gamma/(\epsilon q)=\chi_Q^{O(1)}T/16$
reports. After $\Theta(Q)$ actual local updates a separate
extraction and restart enforces the source update horizon and is paid
by those updates. Queries that only change $t$ do not count toward it.

Initialization and restarts use the order specified in
Section~\ref{sec:accounting}. In particular, a fresh cache is never
treated as a report authorizing an update to a running instance.

Finally, if no update is accepted, we recover a potential once.

\begin{lemma}[Potential recovery at termination]\label{eng:terminal}
If the cost test fails and the min-ratio query finds no
accepted candidate, one static shortest-path computation on the
represented logical augmented graph returns a potential $\pi$ such that
\begin{align}
 |(\mathsf B^\top\pi)_e-\varphi_p(f_e)-\mu b_e'(f_e)|
 &\le r\mu\bigl(k_p(f_e,\mu)+\ell_e(f_e)\bigr),
                                      \label{eng:edge-residual}\\
 |\pi_v-\mu b_v'(a_v)|&\le r\mu\ell_v(a_v),\label{eng:sink-residual}\\
 r&=16\chi_Qq\le(1024\lambda)^{-1}.\nonumber
\end{align}
The choice of $K_p$ also makes $r$ smaller than every fixed
$p$-dependent radius used in the dual bound.
The computation costs $Q\poly(\mathcal L)\polylog n$ time,
including the original-vertex records, and $\widehat\mu/\mu\in[1/2,2]$.
\end{lemma}

\begin{proof}
The positive-helper lift of Lemma~\ref{tool:helpers}
inflates the length of a logical circulation by at most $9/8$.
The failed query therefore gives
$|\widehat g^\top d|\le\rho\norm{Ld}_1$ for logical
circulations, with the fixed value
$\rho=(9/8)\chi_Qq$. Lemma~\ref{tool:difference} gives a potential $y$ with
\begin{equation}\label{eng:difference-system}
 |\widehat g-\mathsf A^\top y|\le(17/16)\rho L.
\end{equation}
The magnitude bounds proved below meet that lemma's hypotheses.
We perform this computation on the original augmented graph and
need no potentials at internal copies.

Set $\pi=\widehat\mu y$. Multiply
\eqref{eng:difference-system} by $1+\beta$ and use
\eqref{eng:directional-rewrite}. The exact-gradient residual is at most
\[
 \bigl((17/16)(1+C_p\epsilon^\sigma)\rho+
              C_p\epsilon^\theta+2C_p\epsilon^\sigma\bigr)L
 \le2\chi_QqL.
\]
The identity $\mu(1+\beta)=\widehat\mu$ relates the recovered potential
to the true gap scale. Finally metric stability,
the factor-two scale band, and the stored lengths give
\[
 L_e\le8\bigl(k_p(f_e,\mu)+\ell_e(f_e)\bigr),
 \qquad L_v\le8\ell_v(a_v).
\]
Multiplication by $\mu$ gives the claimed residuals.
The normalizer bound is \eqref{eng:normalizer-accuracy}.
\end{proof}

\begin{lemma}[Optimization bound]\label{eng:engine}
Assume the discovery process supplies at most $Q$ represented records,
with insertions at zero flow and barrier switches only at eligible
vertices whose absorption has just been reported. Suppose also
that $|\Phi|=O_p(Q\mathcal L)$ throughout the run, including
immediately after the last accepted step.
The optimization procedure terminates with either a bound $J\le F+e$ or
the potential of Lemma~\ref{eng:terminal}. Its maintenance
work is
\begin{equation}\label{eng:total-work}
 (Q+T+I)\chi_Q^{O(1)}\polylog Q,\qquad
 T=O_p(Q\mathcal L/\Gamma),
\end{equation}
where $I$ counts supplied insertions and switches.
It preserves exact feasibility and the report invariant, and
satisfies \eqref{eng:descent-clock} and \eqref{eng:gap-floor}.
With the discovery parameters, all endpoint and cache slacks are at
least $(CQ)^{-1/\alpha}$, for a fixed $p$-dependent $C$.
\end{lemma}

\begin{proof}
Each accepted step decreases the potential by at least $\Gamma/2$.
A zero-flow insertion leaves it unchanged, and a barrier switch
decreases it. This proves the
step bound and excludes infinitely many accepted steps.
Summing the work of affine queries, reports, tangent updates, and
rebuilds gives \eqref{eng:total-work}. A failed query terminates the run, so
only one terminal shortest-path computation is needed.

The same potential bound controls the slacks used by the data structure.
The gap floor and the lower barrier floors bound every positive
barrier contribution by $CQ\mathcal L$.
The expanded and edge formulas then bound each
$s^{-\alpha}$ by $CQ$, since $\alpha\mathcal L=O(1)$.
For a frontier with $a\ge0$, put
$U=(c/(c-a))^\alpha$, $V=(1+a)^{-\alpha}$.
Its normalized formula implies
$c(U-1)\le\alpha CQ\mathcal L/\lambda+1$.
Thus $(c-a)^{-\alpha}=c^{-\alpha}U\le CQ$. Its other slack is
at least one. For $a=-b<0$, the inequality
$c((1+b/c)^{-\alpha}-1)\ge-\alpha b$ instead gives
$(1+a)^{-\alpha}\le1+\alpha CQ\mathcal L/\lambda+\alpha$.
The other slack is again at least one.
Hence $\log(1/s)=O_p(\mathcal L\log Q)$ for every slack.
The edge box bounds $J\le QB_0^p/p$, while
$e/(4Q)\le\mu$ at all charged endpoints.
Caches are actual past values, and epoch references are
within fixed factors of these scales.
Consequently the lengths, their inverses, the gradient magnitudes,
and the inverse tolerances are bounded by $2^{\polylog Q}$.
These are the range bounds used by the graph tools.
\end{proof}
\subsubsection{The dual bound on the original graph}\label{sec:duality-proof}

Suppose the cost test fails, there is no pending expansion, and the
cycle search returns no improving direction. Lemma~\ref{eng:terminal}
then supplies a potential $\pi$ on the known graph. We will bound
the cost of extending it to the input graph. The key point is to
charge the common shift to the source mass and avoid summing the
capacities of unread vertices. Set
\begin{equation}\label{dual:clip}
 M=16\lambda\widehat\mu,\qquad
 w_v=(\pi_v-M)_+\quad(v\in S),\qquad w_v=0\quad(v\notin S).
\end{equation}

\begin{lemma}[Potentials on the frontier]\label{dual:frontier}
Every frontier vertex has $\pi_v<7\lambda\mu<M$. Consequently
$\supp(w)\subseteq H$, and every original edge incident to a nonzero
coordinate of $w$ is already represented.
\end{lemma}
\begin{proof}
The empty-queue invariant gives $a_v<3c_v/4$. With
$A=A_{c_v}(a_v)$ and $B=B(a_v)$ from
\eqref{eq:frontier-derivative}, we have $A\le4^{1+\alpha}<6$.
The frontier derivative and length are $\lambda(A-B)$ and
$\lambda(A+B)$. Thus \eqref{eng:sink-residual} implies
\[
 \pi_v/\mu\le\lambda\big((1+r)A-(1-r)B\big)<7\lambda.
\]
Since $\widehat\mu/\mu\ge1/2$, the clipping level is at least
$8\lambda\mu$. All coordinates outside $H$ vanish after clipping.
Every row in $H$ has been fully read, proving the last assertion.
\end{proof}

We next bound the contribution of the original edges. Write
$p'=p/(p-1)$, and recall
\[
 j_p(f)=\frac{|f|^p}{p},\qquad
 h_p(v)=\frac{|v|^{p'}}{p'},\qquad
 k_p(f,\mu)=\mu^{-1/p}
           (1+|f|/\mu^{1/p})^{(p-2)/2}.
\]
We specify fixed constants that suffice for the edge estimates.
Let
\begin{align*}
 D_p&=2^{\max\{(p-2)/2,0\}},&
 \rho_p&=\min\{2,p'\},\\
 C_{p,0}&=
 \begin{cases}
  2^{2-p'}D_p^{p'}/p',&p\ge2,\\
  (p'-1)2^{p'-3},&1<p<2,
 \end{cases}
 &C_{p,1}&=\frac{p'-1}{2}\,2^{|p'-2|}D_p^2,\\
 C_{p,\mathrm F}&=\max\{1,C_{p,0},C_{p,1}\},&
 s_p&=\min\{(2D_p)^{-1},(16C_{p,\mathrm F})^{-1/\rho_p}\}.
\end{align*}
The two expressions for $C_{p,0}$ agree at $p=2$. The fixed constants
in the algorithm are chosen sufficiently conservatively that
\begin{equation}\label{dual:constant-choices}
 \begin{split}
 K_p&\ge\max\{1024,16s_p^{-1/2},r_p^{-1}\},\qquad B_0=K_pQ^3,\\
 r\le r_p&\le
 \min\{1/16,\,[4(2D_p+3/p)]^{-1},\,s_p/4\}.
 \end{split}
\end{equation}
The absorption estimates also use the already imposed bound
$r\le(1024\lambda)^{-1}$. All constants above depend only on the
fixed exponent $p$. Increasing $K_p$ and decreasing $r_p$
preserves the inequalities.

\begin{lemma}[Terminal edge bounds]\label{dual:edge-box}
At a failed query, put $V_p=\sum_e|f_e|^p$. Then $m>0$ and
\begin{equation}\label{dual:box-bounds}
 V_p^{1/p}\le4Qm^{1/p},\qquad
 \mu^{1/p}\le4Q,\qquad
 \max_e|f_e|\le B_0/256.
\end{equation}
For every edge coordinate,
\begin{equation}\label{dual:barrier-bounds}
 \ell_e(f_e)\le3/B_0,\qquad
 |b_e'(f_e)|\le4|f_e|/B_0^2,\qquad
 k_p(f_e,\mu)^{-1}\le8Q^{3/2}.
\end{equation}
\end{lemma}
\begin{proof}
Orient each edge along its actual flow and cancel directed cycles,
obtaining $\bar f$ with the same divergence, the same edge signs,
and $|\bar f_e|\le|f_e|$. The acyclic remainder decomposes into
paths carrying total positive divergence at most
\[
 \sum_v(\Delta_v-a_v)_+
       \le\tau+\sum_v(-a_v)_+\le\tau+N\le2Q.
\]
Hence $|\bar f_e|\le2Q$. We use this decomposition only to compare costs. The algorithm
never constructs it.

Put $u_e=|f_e|$ and $\xi_e=u_e-|\bar f_e|\ge0$.
The difference $\bar f-f$ is an edge circulation, so
\[
 \sum_e\operatorname{sgn}(f_e)
                  (\mathsf B^\top\pi)_e\xi_e=0.
\]
The symmetric barrier derivative has the sign of $f_e$.
Multiplying \eqref{eng:edge-residual} by $\xi_e$ in that
orientation and summing gives
\begin{align}\label{dual:moment-start}
 \sum_eu_e^{p-1}\xi_e
 &\le r\mu\sum_e k_p(f_e,\mu)\xi_e\nonumber\\
 &\quad+\mu\sum_e
          \bigl(r\ell_e(f_e)-|b_e'(f_e)|\bigr)\xi_e.
\end{align}
For $x=|f_e|/B_0$ and $\beta=1+\alpha\ge1$, the edge barrier
satisfies
\[
 \frac{|b_e'(f_e)|}{\ell_e(f_e)}
 =\frac{(1-x)^{-\beta}-(1+x)^{-\beta}}
        {(1-x)^{-\beta}+(1+x)^{-\beta}}
 =\tanh(\beta\operatorname{arctanh}x)\ge x.
\]
If $u_e\ge2rB_0$, the last parenthesis in
\eqref{dual:moment-start} is nonpositive. Otherwise
$u_e/B_0<2r\le1/8$, and the explicit formula, $\alpha\le1/4$,
and $B_0\ge1$ give $\ell_e(f_e)\le3/B_0$. In all cases
\begin{equation}\label{dual:barrier-sign}
 r\ell_e(f_e)-|b_e'(f_e)|\le3r/B_0.
\end{equation}

For $t\ge0$ we have the elementary inequality
\begin{equation}\label{dual:metric-moment}
 t(1+t)^{(p-2)/2}\le D_p(1+t^p).
\end{equation}
For $t\le1$ the left side is at most $D_p$. For $t\ge1$ it is
at most $D_pt^{p/2}\le D_pt^p$, including when $p<2$.
With $t_e=u_e/\mu^{1/p}$, $m\le Q$, and
$\mu=(V_p/p-F)/Q\le V_p/(pQ)$, this yields
\[
 \mu\sum_e k_p(f_e,\mu)u_e
   =\mu\sum_e t_e(1+t_e)^{(p-2)/2}
   \le D_p(m\mu+V_p)\le2D_pV_p.
\]
Also, $u_e<B_0$ gives
\[
 \frac{3r\mu}{B_0}\sum_eu_e\le3rm\mu\le\frac{3r}{p}V_p.
\]
Finally, H\"older's inequality and $|\bar f_e|\le2Q$ imply
\[
 \sum_eu_e^{p-1}\xi_e
   =V_p-\sum_eu_e^{p-1}|\bar f_e|
   \ge V_p-2Qm^{1/p}V_p^{(p-1)/p}.
\]
Combining these estimates with \eqref{dual:moment-start} gives
\begin{equation}\label{dual:moment-bound}
 V_p\le2Qm^{1/p}V_p^{(p-1)/p}
                 +r(2D_p+3/p)V_p
       \le2Qm^{1/p}V_p^{(p-1)/p}+V_p/4.
\end{equation}
The failed cost test has $J>F\ge0$, so $V_p>0$ and $m>0$.
Dividing proves $V_p^{1/p}\le(8/3)Qm^{1/p}\le4Qm^{1/p}$.
It follows that
\[
 \mu^{1/p}\le4p^{-1/p}Q\le4Q,\qquad
 \max_e|f_e|\le4Qm^{1/p}\le4Q^2\le B_0/256.
\]
This proves \eqref{dual:box-bounds} even if the maintained flow contains cycles.

On $|f_e|\le B_0/256$, the edge barrier formula gives
$\ell_e\le3/B_0$. Since $b_e'(0)=0$, the mean value theorem
and
\[
 b_e''(f)=(1+\alpha)
       \bigl((B_0-f)^{-2-\alpha}+(B_0+f)^{-2-\alpha}\bigr)
       \le4/B_0^2
\]
give the derivative bound in \eqref{dual:barrier-bounds}.
For its last assertion, if $p\ge2$ then
$k_p(f_e,\mu)^{-1}\le\mu^{1/p}\le4Q$.
If $1<p<2$, put $\kappa=(2-p)/2\in(0,1/2)$.
Using $(1+t)^\kappa\le1+t^\kappa$, we obtain
\begin{align*}
 k_p(f_e,\mu)^{-1}
 &\le\mu^{1/p}+\sqrt\mu\,u_e^\kappa\\
 &\le4Q+(4Q)^{p/2}(4Q^2)^\kappa
   =4Q+4Q^{2-p/2}\le8Q^{3/2}.
\end{align*}
This finishes the proof. In particular, the box size did not require
a lower bound on $\mu$.
\end{proof}

\begin{lemma}[Edge Fenchel errors]\label{dual:fenchel}
Let $v_e=(\mathsf B^\top\pi)_e$ and define
\[
 H_{\ed}=\sum_e\bigl(j_p(f_e)+h_p(v_e)-f_ev_e\bigr).
\]
Then $H_{\ed}\le m\mu/16$.
\end{lemma}
\begin{proof}
Lemma~\ref{dual:edge-box} and
\eqref{eng:edge-residual} imply
\begin{equation}\label{dual:unbarred-residual}
 |v_e-j_p'(f_e)|\le s\mu k_p(f_e,\mu),\qquad s\le s_p.
\end{equation}
Indeed, the barrier length and derivative contribute, after division
by $\mu k_p$, at most
\[
 \frac{24rQ^{3/2}}{B_0}+\frac{128Q^{7/2}}{B_0^2}.
\]
Thus one may take
$s\le2r+128/K_p^2\le s_p$ by \eqref{dual:constant-choices}.

For each edge we will use the implication
\begin{equation}\label{dual:scalar-fenchel}
 \begin{split}
 |v-j_p'(f)|&\le s\mu^{(p-1)/p}
                     (1+|f|/\mu^{1/p})^{(p-2)/2}\\
 &\Longrightarrow\
 j_p(f)+h_p(v)-fv\le C_{p,\mathrm F}s^{\rho_p}\mu
 \end{split}
\end{equation}
for $0<s\le(2D_p)^{-1}$.
Set
\[
 t=f/\mu^{1/p},\qquad
 y=j_p'(t)=\operatorname{sgn}(t)|t|^{p-1},\qquad
 z=\frac{v-j_p'(f)}{\mu^{(p-1)/p}}.
\]
Then $|z|\le s(1+|t|)^{(p-2)/2}$. Conjugacy and homogeneity
give the exact identity
\begin{equation}\label{dual:scaled-fenchel}
 \frac{j_p(f)+h_p(v)-fv}{\mu}
     =h_p(y+z)-h_p(y)-h_p'(y)z.
\end{equation}

First suppose $|t|\le1$. Then $|y|\le1$ and $|z|\le D_ps$.
For $p\ge2$, the signed power $h_p'$ is globally
$(p'-1)$-H\"older with constant $2^{2-p'}$. Integrating this
bound along the segment from $y$ to $y+z$ bounds the right side
of \eqref{dual:scaled-fenchel} by
\[
 \frac{2^{2-p'}}{p'}|z|^{p'}\le C_{p,0}s^{p'}.
\]
The near-zero estimate for $1<p<2$ is established in
Section~\ref{sec:subquadratic-proof}.

Now suppose $|t|>1$. The relative perturbation satisfies
\[
 \frac{|z|}{|y|}\le D_ps|t|^{-p/2}\le1/2.
\]
The segment from $y$ to $y+z$ has constant sign and magnitude
between $|y|/2$ and $3|y|/2$. Its second derivative therefore
satisfies
\[
 h_p''\le(p'-1)2^{|p'-2|}|y|^{p'-2}
        =(p'-1)2^{|p'-2|}|t|^{2-p}.
\]
Moreover, $|t|^{2-p}|z|^2\le D_p^2s^2$.
Taylor's integral formula bounds
\eqref{dual:scaled-fenchel} by $C_{p,1}s^2$.
Since $s\le1$ and $\rho_p=\min\{2,p'\}$, this proves
\eqref{dual:scalar-fenchel} in both regions.
The argument uses no second derivative of $j_p$ at zero and also
covers $1<p<2$.

Finally $C_{p,\mathrm F}s_p^{\rho_p}\le1/16$.
Apply \eqref{dual:scalar-fenchel} to every edge using
\eqref{dual:unbarred-residual} and sum.
\end{proof}

It remains to bound the absorption terms in the truncation loss.
For an expanded vertex define the support function of $[-1,c]$ by
$\sigma_c(\pi)=c\pi_++(-\pi)_+$.

\begin{lemma}[Absorption errors]\label{dual:sinks}
The terminal potential satisfies
\begin{align}
 \sum_{v\in H}\bigl(\sigma_{c_v}(\pi_v)-a_v\pi_v\bigr)
     &\le(1+r)\mu W_H,\label{dual:expanded-gap}\\
 (-a_v\pi_v)_+&\le\lambda\mu\frac{r^2}{1-r}
                      \quad(v\in U).\label{dual:frontier-product}
\end{align}
The second bound is independent of $c_v$.
\end{lemma}
\begin{proof}
For an expanded vertex the derivative is
$(c-a)^{-1-\alpha}-(1+a)^{-1-\alpha}$ and its length is the
sum of those two terms. If $\pi\ge0$, the residual bound gives
\[
 (c-a)\pi\le(1+r)\mu(c-a)^{-\alpha}.
\]
If $\pi<0$, it instead gives
$(1+a)(-\pi)\le(1+r)\mu(1+a)^{-\alpha}$.
These are the two cases of the support-function gap. Summing and
using the definition of $W_H$ proves \eqref{dual:expanded-gap}.

On the frontier write $A=(1-a/c)^{-1-\alpha}$ and
$B=(1+a)^{-1-\alpha}$. If $a\ge0$, then
$A\ge1$ and $B\le1/(1+a)$. The lower residual inequality yields
\[
 -a\pi\le\lambda\mu a
           \left(\frac{1+r}{1+a}-(1-r)\right).
\]
The maximum of the expression after $\lambda\mu$ over $a\ge0$
is $(\sqrt{1+r}-\sqrt{1-r})^2\le r^2/(1-r)$.
If $a=-b<0$, then $0<b<1$, $A\le1$, and $B\ge1/(1-b)$.
The upper residual inequality now gives
\[
 -a\pi\le\lambda\mu b
           \left((1+r)-\frac{1-r}{1-b}\right),
\]
whose maximum is the same. Both bounds are nonnegative after taking
the positive part. This proves \eqref{dual:frontier-product}.
\end{proof}

\begin{lemma}[The final dual bound]\label{lem:terminal-dual}
If the cost test fails and the min-ratio query fails, the
vector $w$ in \eqref{dual:clip} satisfies
\begin{equation}\label{dual:original-gap}
 J-\cD(w)<\frac{Q\mu}{2},\qquad
 \cD(w)>F+e/4.
\end{equation}
It can be written explicitly and verified in
$Q^{1+o(1)}\polylog n$ time, using only already represented
original edges.
\end{lemma}
\begin{proof}
Truncation contracts each potential difference, so
$h_p((\mathsf B^\top w)_e)\le h_p((\mathsf B^\top\pi)_e)$.
Every unrepresented edge has both endpoint values zero by
Lemma~\ref{dual:frontier}. Conservation gives
$\sum_e f_e(\mathsf B^\top\pi)_e
  =\Delta^\top\pi-a^\top\pi$.
Moreover $\pi_v-w_v\le M$ and $\Delta\ge0$.
Substituting these facts into the original dual, with $w=0$ on $U$,
gives
\begin{equation}\label{dual:clipping-identity}
 J-\cD(w)\le H_{\ed}+\tau M
       +\sum_{v\in H}(d_vw_v-a_v\pi_v)
       -\sum_{v\in U}a_v\pi_v.
\end{equation}
For $v\in H$, discovery proved $d_v=c_v$, and
$d_vw_v\le c_v(\pi_v)_+\le\sigma_{c_v}(\pi_v)$.
Lemmas~\ref{dual:fenchel} and~\ref{dual:sinks} imply
\begin{equation}\label{dual:gap-sum}
 J-\cD(w)\le\mu\left(
       m/16+32\lambda\tau+(1+r)W_H
                    +N\lambda\frac{r^2}{1-r}\right).
\end{equation}
Here $M\le32\lambda\mu$ was used. We have
$m\le R<Q/2^{34}$, $N\le\tau+R<Q$,
$W_H<Q/2^{14}$, and $32\lambda\tau=Q/2^{11}$.
Also $r\le(1024\lambda)^{-1}$. These bounds make the
parenthesis strictly smaller than $Q/2$.
Since $Q\mu=J-F$ and the failed cost test gives $J-F>e/2$,
\[
 \cD(w)>J-(J-F)/2=F+(J-F)/2>F+e/4.
\]
This proves the dual bound without a term proportional
to the total frontier capacity.

The output can be checked on the represented graph.
Verify nonnegativity, zero frontier values, and that all expanded rows
and source records are present. Every edge with a nonzero potential difference is
then known, so evaluating $\cD(w)$ takes one pass. The strict margin
above gives $\cD(w)>F$. There is only one recovery and check per
threshold computation.
\end{proof}
\subsubsection{Update order and total running time}\label{sec:accounting}

We complete the running-time argument for
Algorithm~\ref{alg:threshold}. The same conventions apply at $p=1$,
with an exact linear cost and no scale restarts.

Keep the initial feasible flow on explicit arrays. Before starting
the data structure, test its cost, expand all currently eligible
frontier vertices, and then initialize the structure and all caches
once. At a restart, first materialize the current flow and retire the
old representation. Use the same preparation on the resulting arrays.
This order ensures that an initial cache is never used as a report
authorizing an update to a running instance.

During a live run, a cycle application returns the actual values
of its reported coordinates. Refresh their labels and tangents and
enqueue any frontier vertex with reported absorption at least
$c_v/2$. Test the cost before expanding the queue. If the run continues,
finish every pending expansion before querying for another cycle.
At a newly inserted edge the flow and normalized barrier are zero.
Refresh the tangent interval's edge-count allowance after insertions,
and check the scale again before the next query.

At an expansion, switch the barrier and charge the entire degree
before reading the row. Finish that row before the next query or
restart. The discovery budget proves at that moment that
$d_v\le R<Q/2^{34}$. Thus completing the row takes only a small
fraction of the allowed update horizon.

More precisely, let $C_{\rm row}$ bound the number of local
data-structure updates per read incidence, including any new ports
and absorption edges. Declare a horizon
$4(C_{\rm row}+1)Q$ and request a restart after
$(C_{\rm row}+1)Q$ updates. If a row is in progress, complete it
before honoring that request. The declared horizon is still
respected. At $p=1$, insert the two opposite arcs together.
If a report-refresh batch is interrupted, materialize the flow and
reinitialize before using any partly refreshed cost or gradient.
Every such restart follows $\Theta(Q)$ updates and is paid by them.

At termination, we check the proposed answer on the known graph. For a cost
answer, materialize the flow once and check conservation,
all source records, $a_v\le d_v$, and $J\le F+e$.
Lemma~\ref{lem:negative-removal} gives $P^*\le F+e$.
For a potential answer, check nonnegativity, zero frontier values,
and that every expanded row is complete. Every unknown edge then
has zero potential difference, so $\cD(w)>F$ can be checked by one
pass over the known graph. At $p=1$, also check the Lipschitz
inequalities. The shifted-flow cost exit checks both directed
records and their nonnegative values $y_a$.

Between ordinary circulation steps we need neither the entire flow
nor a recovered potential.
Each final pass takes $Q^{1+o(1)}\polylog n$ time. A failed check
discards the attempt and does not change the outer bisection bounds.

The discovery budget and the descent estimate give
\[
 R=O(\tau\polylog((\tau+2)/e)),\qquad
 T=O(Q\mathcal L/\Gamma),\qquad I=O(\tau+R).
\]
Here $I$ counts insertions and switches, including the constant
number of port records per incidence. The report bound is
\[
 \chi_Q^{O(1)}\frac{T\Gamma}{q\epsilon_{\tr}}
       =O(T\chi_Q^{O(1)}).
\]
Section~\ref{sec:engine} pays scale restarts by the change in
$\log\mu$, and the update count pays horizon restarts.
Including initialization and the final pass, one threshold call
has uniform expected time
\begin{equation}\label{eq:threshold-work}
 (Q+T+I)\chi_Q^{O(1)}\poly(\mathcal L)\polylog n.
\end{equation}
For fixed $p$ and inverse-polynomial $e$,
$Q=\tau\polylog\tau$ and
$q^{-1},\epsilon_{\tr}^{-1},\Gamma^{-1},\chi_Q=\tau^{o(1)}$.
This proves the claimed almost-linear bound. The range estimates
hold for every charged prefix, so the budget and graph-tool
parameters can be fixed before the adaptive updates begin.

To obtain a bound that holds with high probability, let $B$ be a
uniform upper bound on the expected work of an
attempt, including the graph-tool reliability parameter. Run it
with work cap $8B$, discarding it if the cap is reached. Markov's
inequality bounds this event by $1/8$. If the chosen graph-tool
implementation has a correctness failure probability, give it
at most $1/8$ per attempt and also allocate its total failure
probability over all declared attempts and operations.
An always-correct implementation needs only the work cap.

Start every retry from the saved initial flow with independent
randomness. Conditional on the preceding bisection and retry
history, the adaptive-update guarantee gives the same expected
bound. Each attempt succeeds before its cap with probability
at least $3/4$. Hence $S$ retries all fail with probability at
most $4^{-S}$.

There are $K=O(\log((\tau+2)/\delta))$ thresholds for $p>1$,
and $K=O(\log(\tau+2))$ at $p=1$. Set
$S=\lceil\log_4(2K/\eta)\rceil$, where
$\eta=\min\{1/4,n^{-A}\}$. Assign any source-tool correctness
failures total probability at most $\eta/2$. A union bound gives
overall success probability at least $1-\eta$, within $8KSB$
time. At $p=1$, include the final exact flow call in this allocation.
Since $\tau<\vol(G)<n^2$, these additional logarithmic factors
are absorbed into $\polylog n$.

\begin{proof}[Proof of Lemma~\ref{thm:threshold}]
The budget~\eqref{idea:budget} bounds discovery and accepted
circulations. Insertions and switches satisfy $I=O(\tau+R)$, so
\eqref{idea:maintenance} gives the total time. A cost exit is valid
by Lemma~\ref{lem:negative-removal}. Otherwise finitely many accepted
steps lead to a failed min-ratio query, and~\eqref{idea:clipping}
gives the second alternative. The required bounds are Lemmas~\ref{lem:joint-bank},
\ref{eng:engine}, and~\ref{lem:terminal-dual}, with total work
given by~\eqref{eq:threshold-work}.
\end{proof}

\subsubsection{Recovering a feasible flow}\label{sec:recovery}

A cost answer allows negative absorption. Lemma~\ref{lem:negative-removal}
proves that a feasible flow of no greater cost exists. To compute one
without explicitly decomposing the flow into paths, we use its edge
magnitudes as capacities in a single maximum-flow problem.

\begin{lemma}[Primal recovery]\label{lem:primal-recovery}
Fix $p>1$, $C>0$ and $\tau^{-C}\le\delta\le1$. Suppose a stored
flow $(f,a)$ and a potential $u\ge0$ satisfy
\[
 \mathsf Bf+a=\Delta,\qquad a\le d,\qquad J_p(f)-\cD(u)\le\delta/2.
\]
If the stored graph, including the source list and degrees, has
$O(\tau\polylog((\tau+2)/\delta))$ records, we can recover a feasible
pair $(\widehat f,\widehat a)$ with
$J_p(\widehat f)-\cD(u)\le\delta$ in
$\tau^{1+o_{p,C}(1)}\polylog n$ time with high probability, without
further graph queries.
\end{lemma}
\begin{proof}
The stored flow may have negative absorption. By the proof of
Lemma~\ref{lem:negative-removal}, a feasible flow exists along the
signs of $f$ with magnitude at most $\min\{|f_e|,\tau\}$ on each
edge. We round these upper bounds upward so that a single integer
flow computation will find a feasible solution.

Let $R$ be the number of stored records, including the source list.
Choose the largest $\eta=2^{-k}$, $k\in\mathbb Z_{\ge0}$, satisfying
$R\eta(\tau+1)^{p-1}\le\delta/2$.
Orient each nonzero edge along $f$ and give it capacity
\[
       c_e=\eta\left\lceil\frac{\min\{|f_e|,\tau\}}{\eta}\right\rceil .
\]
Add an arc from a supersource to each source vertex with capacity
$\Delta_v$, and an arc from each stored vertex to a supersink with
capacity $\min\{d_v,\tau\}$. The preceding existence argument
shows that this network has a flow of value $\tau$.

After scaling capacities by $1/\eta$, find such a flow using the
integer maximum-flow algorithm of~\cite{CKL22}. All capacities are
$(\tau+R+2)^{O_{p,C}(1)}$. We may pad the network with $\tau$ disjoint zero-capacity arcs
so that these bounds are polynomial in its size. Scale the answer back, and let
$(\widehat f,\widehat a)$ be the corresponding original flow and
absorptions. For $b_e=\min\{|f_e|,\tau\}$,
$|\widehat f_e|\le b_e+\eta$. Hence
\[
 J_p(\widehat f)
 \le J_p(f)+R\eta(\tau+1)^{p-1}
 \le\cD(u)+\delta .
\]
The first inequality follows by integrating the derivative of
$t^p/p$ over an interval of length at most $\eta$ contained in
$[0,\tau+1]$. This single maximum-flow call and the materialization
of its answer take
$\tau^{1+o_{p,C}(1)}\polylog n$ time. All graph information used
in the call has already been read.
A direct check of conservation, capacities, and value verifies
the answer. Independent capped attempts give the claimed success
probability.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} for $p\ge2$]
If $\Delta\le d$, return $(0,\Delta,0)$. Otherwise $\tau\ge2$.
Run the bisection in Section~\ref{sec:completion} to width $\delta/2$,
using $e=\delta/8$. Lemma~\ref{thm:threshold} bounds the cost of each
call, and the checks above ensure that we retain witnesses for both
endpoints. The interval contracts to the required width in
$O(\log((\tau+2)/\delta))$ calls. The upper witness meets the size
bound of Lemma~\ref{lem:primal-recovery}, which yields the claimed
primal--dual gap. Allocating half the failure probability to bisection
and half to recovery gives the theorem.
\end{proof}
\section{The range \texorpdfstring{$1\le p<2$}{1 at most p less than 2}}
\label{sec:other-exponents}

The expansion rule uses the absorption barriers alone. It therefore
survives two different changes to the edge cost. For $1<p<2$ the
derivative is continuous but changes rapidly near zero. We shorten
the steps to account for this. At $p=1$ the derivative has a jump.
We replace each edge by two arcs with linear costs and use
integrality to recover an exact optimum.

\subsection{The range \texorpdfstring{$1<p<2$}{1 less than p less than 2}}
\label{sec:subquadratic}

Every newly discovered edge enters with flow zero. When $1<p<2$,
$j''(f)=(p-1)|f|^{p-2}$ diverges as $f$ approaches zero. Thus a
quadratic Taylor bound fails precisely at the point where a local
algorithm must begin updating the edge.

We retain the metric~\eqref{idea:metric}. Its value at zero is
$\mu^{-1/p}$, which is finite. The appropriate estimate near zero
is H\"older continuity of the derivative,
\[
 |\varphi_p(x+d)-\varphi_p(x)|
       \le 2^{2-p}|d|^{p-1}.
\]
Away from zero, the usual second-derivative estimate still applies.
Combining the two regions gives a bound valid at every flow.

\Needspace{7\baselineskip}
\begin{lemma}[Edge estimates near zero]\label{lem:subquadratic}
Fix $1<p<2$, $x,d\in\R$, and $\mu>0$. Let
$j(x)=|x|^p/p$, $\varphi_p=j'$, and
$k_p(x,\mu)=\mu^{-1/2}(|x|+\mu^{1/p})^{(p-2)/2}$.
If $0<s\le1/16$ and $|d|k_p(x,\mu)\le s$, then
\[
 \frac{|\varphi_p(x+d)-\varphi_p(x)|}{\mu}
       \le O_p(s^{p-1})k_p(x,\mu),\qquad
 0\le j(x+d)-j(x)-j'(x)d\le O_p(\mu s^p).
\]
The metric changes by at most a constant factor on this segment.
\end{lemma}

For comparison, the corresponding powers for $p\ge2$ are $s$ and
$s^2$. The proof rescales by $\mu^{1/p}$ and separates
$|x|\le\mu^{1/p}$ from its complement. We give it in
Section~\ref{sec:subquadratic-proof}, together with the remaining
changes to the convergence argument.

These estimates determine the reporting radius and step size. Let
$q=Q^{-o(1)}$ be the min-ratio tolerance. For $p\ge2$ we choose
the reporting radius $\epsilon_{\tr}$ to be a sufficiently small
multiple of $q$. In the present range choose instead
\[
 \epsilon_{\tr}^{p-1}\le c_pq,\qquad
 \Gamma=q\epsilon_{\tr}/16,
\]
where $c_p>0$ is small enough. The derivative error is then smaller
than the accepted gradient decrease, and the Taylor remainder is
smaller than $\Gamma/2$. The tangent sum has error
$O_p(m\bar\mu\epsilon_{\tr}^p)$, which is still a small fraction
of $J-F$. Thus the same descent and cost-maintenance arguments apply.

Because $p>1$ is fixed, raising a subpolynomial factor to
$1/(p-1)$ leaves it subpolynomial. Hence
$\epsilon_{\tr}^{-1},\Gamma^{-1}=Q^{o_p(1)}$, and the number of
updates remains almost linear.

The frontier and expanded-vertex estimates involve only the
absorption barriers and are unchanged. The edge estimate is written
using the conjugate cost $h$, whose exponent is now $p'>2$.
After rescaling by $\mu$, a bounded perturbation of the edge law has
conjugacy gap $O_p(\mu)$ per edge. The proof in
Section~\ref{sec:subquadratic-proof} verifies this estimate and
then uses the truncation argument from Section~\ref{sec:duality-proof}.
Consequently~\eqref{idea:clipping} again has right side less than
$Q\mu/2$.

\begin{corollary}\label{cor:subquadratic}
For every fixed $1<p<2$, the reporting radius and step size above
give the threshold alternative of Lemma~\ref{thm:threshold} within
the same work bound. Consequently Theorem~\ref{thm:main} holds in
this range.
\end{corollary}
\subsection{Exact transport at \texorpdfstring{$p=1$}{p equals 1}}
\label{sec:endpoint}

At $p=1$ the cost is the total distance traveled by the mass.
Once we know the relevant region, an ordinary minimum-cost flow
algorithm can solve the problem exactly. To find this region it suffices to compute
a feasible $1$-Lipschitz potential whose value is less than one
unit below the optimum. Integrality will allow us to identify all
edges that can carry optimal flow.

Replace an undirected edge by two opposite directed coordinates.
Ordinary nonnegative directed flows would put a newly inserted
zero-flow edge on the boundary of its feasible interval. This would
prevent us from using the interior circulation updates above.
Instead, allow each directed coordinate to lie in $(-\eta,B)$
and write
\[
 y_a=x_a+\eta>0,\qquad
 f_e=x_e^+-x_e^-=y_e^+-y_e^-.
\]
The equal shifts cancel in conservation. Both new coordinates enter
at $x_a=0$, just as required by the flow interface. The maintained
objective is the linear function
\[
 J(x)=\sum_a y_a,
 \qquad P_1^*\le\sum_e|f_e|\le J(x).
\]
Its value is maintained by fixed path sums, so neither tangent
maintenance nor gap-dependent lengths are needed.

The shift has a price. Inserting a pair of arcs increases $J$ by $2\eta$.
Choose a fixed tolerance $e$ and $\eta=O(e/Q)$ with a sufficiently
small constant. While $J-F>e$,
its increase in the combined potential is
\[
 Q\log\left(1+\frac{2\eta}{J-F}\right)\le2Q\eta/e<1.
\]
Each pair is discovered during a paid row scan. The barrier switch
releases $\Omega(\lambda d_v)$, enough to pay for both the scan and
these small increases. The same joint budget therefore bounds
discovery and circulation steps.

At a failed min-ratio query, recover $\pi$ once and remove the
frontier by $z=(\pi-16\lambda\mu)_+$. The edge estimates give
$|z_v-z_w|\le1+\beta$, where $\beta=O(\mu/B)$.
Set $w=z/(1+\beta)$. This is exactly $1$-Lipschitz on known edges
and zero on every unknown edge. The loss from scaling is small,
and the same conservation argument yields
\[
 J-\cD_1(w)<(J-F)/2.
\]
Section~\ref{sec:endpoint-proof} proves the resulting threshold
alternative in expected $\tau^{1+o(1)}\polylog n$ time.

\stitle{Exact recovery.}

If $\Delta\le d$, return $(0,\Delta,0)$. Otherwise set $e=1/64$
and use the same bisection as before until the
interval width is at most $1/4$. Store the known graph together
with the best potential. This gives a feasible $w$ with
$P_1^*-\cD_1(w)<1$.

To obtain an integer potential, use a common shift $t\in[0,1)$ and define
\[
 u_v^{(t)}=\lfloor w_v+t\rfloor.
\]
A common shift followed by flooring preserves a difference bound
of one, so $u^{(t)}$ is feasible and has no new nonzero coordinates.
For uniform $t$ in $[0,1)$,
\[
 \mathbb E_t\,\cD_1(u^{(t)})=\cD_1(w)>P_1^*-1.
\]
The optimum and every rounded objective are integers. Some shift
must therefore attain $P_1^*$ exactly. Sort the fractional
breakpoints of the nonzero coordinates and choose the best shift
by a single sweep. The work is linear up to a logarithmic factor
in the number of stored potential entries.

To recover the primal flow, let $u$ be the optimal potential just
obtained. Complementary slackness implies that an optimal flow is zero on an edge whose
endpoints both have potential zero. Every edge incident to
$\supp(u)$ has already been read. Thus the stored graph contains
a global optimum. Run the exact minimum-cost flow algorithm from
Section~\ref{sec:preliminaries} once on this source-containing graph,
using edge capacities $\tau$ and absorption capacities
$\min\{d_v,\tau\}$. Cycle cancellation shows that these caps retain
an optimum. We pad the instance to at least $\tau$ arcs when
necessary to make all numerical parameters polynomial in its size. The call returns integer $f,a$ with
\[
 \sum_e|f_e|=\cD_1(u)=P_1^*.
\]
We prove the support and running-time bounds in
Section~\ref{sec:exact-proof}.

\subsection{Proofs}\label{sec:other-proofs}

The first part completes the edge estimates needed for $1<p<2$.
The remaining parts prove the threshold bound and exact recovery
at $p=1$, using the discovery and graph-tool arguments from
Section~\ref{sec:proofs-main}.

\subsubsection{Extending the edge estimates}\label{sec:subquadratic-proof}

\begin{proof}[Proof of Lemma~\ref{lem:subquadratic}]
Rescale $x=\mu^{1/p}y$ and $d=\mu^{1/p}v$. It suffices to
take $\mu=1$ and $|v|(1+|y|)^{(p-2)/2}\le s\le1/16$.
For $1<p<2$, the signed power satisfies
\[
 |\varphi_p(y+v)-\varphi_p(y)|
        \le2^{2-p}|v|^{p-1}.
\]
For equal signs the bound follows from concavity of $t^{p-1}$.
For opposite signs use $A^{p-1}+B^{p-1}\le2^{2-p}(A+B)^{p-1}$.
If $|y|\le1$, then $|v|\le\sqrt2s$, while
$(1+|y|)^{(p-2)/2}\ge1/\sqrt2$. The derivative bound is therefore
at most $4s^{p-1}(1+|y|)^{(p-2)/2}$, and its integral gives
$R_p(y+v,y)\le4s^p$.

If $|y|\ge1$, then $|v|/|y|\le\sqrt2s<1/2$. This segment
avoids zero and has derivative at most $2|y|^{p-2}$. Hence
\[
 |\varphi_p(y+v)-\varphi_p(y)|
       \le4s(1+|y|)^{(p-2)/2}
       \le4s^{p-1}(1+|y|)^{(p-2)/2},
 \qquad R_p(y+v,y)\le2s^2\le2s^p.
\]
These estimates hold with the chosen $S_p$ and require no bound
on the second derivative at zero.

The comparison of the metric along the segment follows from
Lemma~\ref{eng:metric-stability}. Together these are the scalar
estimates~\eqref{eng:scalar-gradient}--\eqref{eng:scalar-remainder}
with $\sigma=p$ and $\theta=p-1$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:subquadratic}]
Use the reporting radius satisfying
$C_p\epsilon_{\tr}^{p-1}\le q/2^{12}$ and set
$\Gamma=q\epsilon_{\tr}/16$, as in~\eqref{eq:step-parameters}.
Lemma~\ref{lem:subquadratic} supplies the two estimates needed for
tangent maintenance and step decrease. Their proofs in
Section~\ref{sec:engine} use only $\sigma>1$ and
$\theta=\sigma-1$, so they apply with $\sigma=p$. The metric
stability, barrier estimates, discovery budget, and graph-tool
operations are unchanged.

For the stopping argument, it remains to verify the near-zero case
of~\eqref{dual:scalar-fenchel}. Use the rescaled variables $t,y,z$
from~\eqref{dual:scaled-fenchel}. When $|t|\le1$, we have
$|y|\le1$, $|z|\le s\le1$, and $p'>2$. The segment between
$y$ and $y+z$ lies in $[-2,2]$, where
\[
 h_p''(x)=(p'-1)|x|^{p'-2}\le(p'-1)2^{p'-2}.
\]
Taylor's integral formula bounds its remainder by
$(p'-1)2^{p'-3}s^2=C_{p,0}s^2$. The argument for $|t|>1$
in Section~\ref{sec:duality-proof} already applies to every $p>1$.
Thus Lemma~\ref{dual:fenchel} and the final truncation bound hold
in the present range as well.

Finally, $q^{-1}=Q^{o(1)}$ and $p>1$ is fixed, so
$\epsilon_{\tr}^{-1},\Gamma^{-1}=Q^{o_p(1)}$. Lemma~\ref{eng:engine}
and the discovery budget give the same almost-linear threshold
bound. Run bisection to width $\delta/2$ and apply
Lemma~\ref{lem:primal-recovery}. Its derivative bound uses only
$p>1$, so the same recovery and probability bounds complete the
proof of Theorem~\ref{thm:main} for $1<p<2$.
\end{proof}
\subsubsection{The threshold computation at \texorpdfstring{$p=1$}{p equals 1}}
\label{sec:endpoint-proof}

We now prove that the two changes in Section~\ref{sec:endpoint}
preserve the running time. Shifting the two directed flows makes
zero a strictly feasible starting point. It also raises the cost
whenever we insert an edge. We first bound this increase and then
show that the final rescaling preserves the dual guarantee.

Every represented graph edge has two opposite directed coordinates
$x_a\in(-\eta,B)$. Write $y_a=x_a+\eta>0$ and $U=B+\eta$.
For the original orientation of an edge, its net flow is
$f_e=x_e^+-x_e^-=y_e^+-y_e^-$.
The two shifts therefore cancel in every conservation equation.
Together with the absorption variables, the maintained state satisfies
\begin{equation}\label{end:state}
 \mathsf A x+a=\Delta,\qquad -1<a_v<c_v,\qquad
 J(x)=\sum_a(x_a+\eta)=\sum_a y_a.
\end{equation}
Here $\mathsf A$ denotes the incidence matrix of the directed arcs.
Adding the ground vertex again turns feasible changes into circulations.
Both coordinates of a new graph edge are inserted at $x_a=0$.
This is a zero-flow insertion for the flow structure and leaves old
conservation equations unchanged. Its cost increase is exactly $2\eta$.

The triangle inequality and Lemma~\ref{lem:negative-removal} give
\begin{equation}\label{end:upper-bound}
 P_1^*\le\sum_e|f_e|\le J(x).
\end{equation}
Thus an upper bound on this shifted linear cost implies an upper bound
on the original optimum. The comparison in the first inequality need
not be computed by the algorithm.

Only a fixed additive accuracy is needed before integer rounding. Set
$e=1/64$ and choose
\begin{align}\label{end:parameters}
 \mathcal L&=2^{12}\left\lceil\log_2\frac{\tau+2}{e}\right\rceil,
 &\lambda&=2^{40}\mathcal L,&Q&=2^{16}\lambda\tau,\nonumber\\
 \alpha&=(2^{16}\mathcal L)^{-1},
 &B&=2^{16}Q^3,&c_v&=\min\{d_v,16Q\}.
\end{align}
Choose $\eta>0$ with
\begin{equation}\label{end:reserve}
 \frac{e}{2^{21}Q}\le\eta\le\frac{e}{2^{20}Q}.
\end{equation}
These parameters are defined afresh for the endpoint. Their logarithmic
reserves imply
\begin{equation}\label{end:elementary-ranges}
 2\log\frac{B+\eta}{\eta}\le\mathcal L,\qquad
 \eta^{-\alpha}\le2,\qquad
 \log(16Q+1)\le\mathcal L.
\end{equation}
Moreover $s^\alpha\le2$ for every edge or absorption slack.
For example, $\mathcal L\ge2^{15}$ and
$\log Q=56\log2+\log\mathcal L+\log\tau<\mathcal L/256$.
Substitution gives all the displayed bounds.

Use the same expanded barrier $E_c$ and frontier barrier $\lambda C_c$
as in Section~\ref{sec:discovery}. A directed edge coordinate has
the normalized barrier
\begin{equation}\label{end:edge-barrier}
 b(x)=\frac{(B-x)^{-\alpha}-B^{-\alpha}
                  +(x+\eta)^{-\alpha}-\eta^{-\alpha}}\alpha.
\end{equation}
Its derivative and length are
\begin{equation}\label{end:edge-metric}
 b'(x)=(B-x)^{-1-\alpha}-(x+\eta)^{-1-\alpha},\qquad
 \ell(x)=(B-x)^{-1-\alpha}+(x+\eta)^{-1-\alpha}.
\end{equation}
For absorption edges we use the weighted barrier length $\ell$, as in
\eqref{eng:barrier-metric}. Let $\Psi$ be the sum of these barriers.
While $G=J-F>0$, write
\begin{equation}\label{end:potential}
 \mu=G/Q,\qquad \Phi=Q\log G+\Psi.
\end{equation}

\begin{lemma}[Edge floor and initialization]\label{end:initial}
Every edge barrier is at least $-\mathcal L$ and vanishes at zero.
The source-funded initialization of Section~\ref{sec:discovery} gives
a state whose net flow $f$ and absorption vector $a$ are feasible for
the original problem, with
\[
 R_0<2\tau,\qquad J_0\le U_0:=(\tau+2)^4,
 \qquad\Psi_0\le4\lambda\tau.
\]
\end{lemma}
\begin{proof}
For $x\ge0$ the upper-slack contribution in
\eqref{end:edge-barrier} is nonnegative. The inequality
$e^{-t}\ge1-t$ gives
\[
 \frac{(x+\eta)^{-\alpha}-\eta^{-\alpha}}\alpha
 \ge-\eta^{-\alpha}\log(1+x/\eta)
 \ge-2\log((B+\eta)/\eta)\ge-\mathcal L.
\]
For $-\eta<x<0$, the lower-slack contribution is positive and the
upper contribution is at least $-\log(1+\eta/B)>-1$.
The value at zero is zero by normalization.

Use Lemmas~\ref{lem:scout} and~\ref{lem:initialization} to construct
the known tree flow, and set $x_e^+=\max\{f_e,0\}$ and
$x_e^-=\max\{-f_e,0\}$. There are $m_0<2\tau$ graph edges and
$|f_e|\le\tau$, so
\[
 J_0=\sum_e|f_e|+2m_0\eta\le2\tau^2+1\le U_0.
\]
For $0\le x\le\tau$, discarding the nonpositive lower-slack term
shows $b(x)\le4\tau/B$. The total edge barrier is therefore
less than one. The absorption estimate in the initialization proof gives
the asserted bound on $\Psi_0$, including its closed-graph branch.
\end{proof}

\stitle{Descent and the discovery budget.}

The objective in \eqref{end:state} is maintained exactly. Give every
directed edge coordinate the fixed linear cost label one and every
sink the label zero. The copied-path fixed-cost interface maintains
$C=\sum_a x_a$, and a scalar counter gives $J=C+2m\eta$.
Thus $\mu=(J-F)/Q$ is known whenever it is positive.
No tangent sum is needed.

At a report cache $z_i$, store the length $L_i=\ell_i(z_i)$. The affine gradient coefficients
are $g_{1,i}=1$ on edge coordinates and zero on absorption variables, and
$g_{0,i}=b_i'(z_i)$. We query
Lemma~\ref{eng:affine} at the parameter $t=1/\mu$.
Unlike \eqref{eng:stored-lengths}, these lengths have no dependence on
the objective scale. Consequently no scale epochs are required.

Choose the primitive envelope $\chi_Q=Q^{o(1)}$ first, then set $q=2^{-24}/(\lambda\chi_Q)$. Put
\begin{equation}\label{end:step-parameters}
 \epsilon_{\tr}=q/2^{16},\qquad
 \Gamma=q\epsilon_{\tr}/16.
\end{equation}
The normalized edge barrier vanishes at zero. Its derivative there
is generally nonzero and is given by~\eqref{end:edge-metric}.

\begin{lemma}[Endpoint descent]\label{end:descent}
Suppose $G>e$, the report invariant holds, and an accepted increment
has copied variation at most $\Gamma/q$ and stored work in
$[-\Gamma,-0.99\Gamma]$. Its entire segment is strictly feasible,
its ending gap is greater than $e/2$, and
\[
 \Phi(z+d)-\Phi(z)\le-\Gamma/2.
\]
The construction uses only reported-coordinate attribute updates.
\end{lemma}
\begin{proof}
Equation~\eqref{end:elementary-ranges} implies the bounds in
\eqref{eng:weighted-calculus}, namely $|b_i'|\le\ell_i$,
$b_i''\le3\ell_i^2$, and $\ell_i s\ge1/2$ for each slack.
Let $W=\|Ld\|_1\le\Gamma/q=\epsilon_{\tr}/16$.
Every point of the segment lies within
$(\epsilon_{\tr}+W)/L_i$ of its cache. The relative change of any
slack is less than $3\epsilon_{\tr}$, proving strict feasibility.
The barrier Taylor remainder is at most $6W^2$, and the exact-gradient
error relative to $\widehat g=g_0+g_1/\mu$ is at most
$16\epsilon_{\tr}L_i$. The error comes only from retaining derivatives between reports.

The objective has no Taylor remainder. Before taking an ending
logarithm, therefore,
\[
 \frac{|\Delta G|}{G}
 =\frac{|\nabla\Phi^Td-\nabla\Psi^Td|}{Q}
 \le\frac{\Gamma+16\epsilon_{\tr}W+2W}{Q}
 \le\frac{3\Gamma}{qQ}<\frac12.
\]
This proves the ending floor $G>e/2$. Now $\log(1+t)\le t$ gives
\[
 \Phi(z+d)-\Phi(z)
 \le-0.99\Gamma+16\epsilon_{\tr}W+6W^2\le-\Gamma/2
\]
by \eqref{end:step-parameters}. The old flow-report interface supplies
the cache invariant and permits all the stated refreshes at actual
reports. No other coordinate attribute is changed between reports.
\end{proof}

The threshold computation uses the following order. On explicit arrays,
first test $J\le F+e$, then finish all eligible frontier activations,
and initialize the structure once. During a live computation, refresh
the actual reports from the last cycle and test the exact cost again.
If that test fails, drain the activation queue before the next affine
query. At each expansion switch the absorption barrier and charge the original
degree before scanning the row. Insert all new arc pairs and
absorption variables at zero. We finish inserting both arcs of a pair
before answering a query or extracting the flow.

Finish every expanded row before the next query or restart.
The update-horizon convention of Section~\ref{sec:accounting}
allows this while keeping each restart within its update budget.
The endpoint has no scale-triggered restarts.

\begin{lemma}[Discovery and step bounds at $p=1$]\label{end:bank}
Throughout a threshold computation,
\begin{equation}\label{end:joint-bank}
 \frac\Gamma2T+(\lambda/8-3\mathcal L-1)(R-R_0)
 \le2Q\mathcal L.
\end{equation}
Every expanded vertex has $c_v=d_v$, and
\begin{equation}\label{end:inventory}
 T\le4Q\mathcal L/\Gamma,\qquad R<Q/2^{34},\qquad
 m\le R,\qquad N\le\tau+R.
\end{equation}
At every charged endpoint $\Psi\le2Q\mathcal L$.
\end{lemma}
\begin{proof}
We insert a pair of arcs only after a failed cost test, so $G>e$ and
\begin{equation}\label{end:birth-debit}
 \Delta\Phi=Q\log(1+2\eta/G)
       \le2Q\eta/e\le2^{-19}<1.
\end{equation}
Further insertions only increase $G$, so this bound holds throughout
the scan. Each new barrier vanishes at zero, and inserting an
absorption edge leaves the cost unchanged. A barrier switch still
decreases the potential by at least
$\lambda c_v/8$ by Lemma~\ref{lem:switch-credit}.

For any prefix within the discovery budget, the edge and expanded floors
give $\Psi\ge-(2m+|H|)\mathcal L\ge-3R\mathcal L$.
Lemma~\ref{end:descent} keeps every charged gap above $e/2$.
There are at most $R-R_0$ pairs inserted after initialization. Hence
\[
 \frac\Gamma2T+(\lambda/8-3\mathcal L-1)(R-R_0)
 \le Q\log(2J_0/e)+4\lambda\tau+3R_0\mathcal L
 \le2Q\mathcal L.
\]
Since $\lambda/8-3\mathcal L-1\ge\lambda/16$, this gives
$R-R_0\le Q/2^{35}$ and the stated bounds on $R,T$.

As in Lemma~\ref{lem:joint-bank}, these inequalities are justified
before a new row is read. Under the provisional bound $R<Q/2^{20}$,
conservation gives $a_v<\tau+N\le2\tau+R$.
A vertex whose capacity was capped at $16Q$ cannot reach the expansion threshold. Thus the next selected row
already has $c_v=d_v$. Switch its absorption barrier, charge its degree,
and apply the preceding budget inequality to the resulting prefix.
The temporarily pending row is included in $R$. It follows that its
degree is affordable before its neighbors are read. Each newly discovered pair of arcs
increases the potential by less than one unit, already allowed for
in the charge for this row.
This closes the induction and proves the inventory bound.

Finally, summing just the increases due to arc insertions bounds
$\Phi$ above by $Q\log J_0+4\lambda\tau+(R-R_0)$.
Subtracting the charged logarithmic floor gives
\[
 \Psi\le Q\log(2J_0/e)+4\lambda\tau+(R-R_0)
       \le2Q\mathcal L.
\]
\end{proof}

The edge barriers can be negative, so their contribution cannot be
discarded when bounding the barrier weights of expanded vertices. The needed bound
instead follows from their combined normalized identity.

\begin{lemma}[Combined barrier weight]\label{end:weight}
Define
\[
 W_{\ed}=\sum_a\bigl((B-x_a)^{-\alpha}+(x_a+\eta)^{-\alpha}\bigr),
 \qquad
 W_H=\sum_{v\in H}\bigl((c_v-a_v)^{-\alpha}+(1+a_v)^{-\alpha}\bigr).
\]
Then, at every charged endpoint,
\begin{equation}\label{end:weight-bound}
 W_{\ed}+W_H\le2\alpha Q\mathcal L+8R<Q/2^{14}.
\end{equation}
Every edge or absorption slack has logarithmic inverse range
$O(\mathcal L\log Q)$.
\end{lemma}
\begin{proof}
There are $2m$ directed edge arcs. Expanding their normalized
barriers together with the barriers on expanded vertices, and discarding the
nonnegative frontier terms, gives
\begin{align*}
 W_{\ed}+W_H
 &\le\alpha\Psi+2m(B^{-\alpha}+\eta^{-\alpha})
                     +\sum_{v\in H}(c_v^{-\alpha}+1)\\
 &\le2\alpha Q\mathcal L+6m+2|H|
 \le2\alpha Q\mathcal L+8R.
\end{align*}
The parameter and inventory bounds prove the final inequality.
For the range assertion, add $\mathcal L$ to every edge and
expanded barrier to make all contributions nonnegative. Their sum is
$O(Q\mathcal L)$ by Lemma~\ref{end:bank}. The normalized formulas
and the frontier argument in Lemma~\ref{eng:engine} then bound every
inverse-$\alpha$ slack by $O(Q)$. Caches are actual earlier values,
so the same range holds there.
\end{proof}

At a failed min-ratio query, the logical potential construction of
Lemma~\ref{eng:terminal} applies to the affine gradient above.
The exact normalizer eliminates its normalizer-error term. The helper
lift, cache error, and length comparison therefore give a
potential $\pi$ satisfying
\begin{align}
 |v_a-1-\mu b_a'(x_a)|&\le r\mu\ell_a(x_a),
       &v_a&=(\mathsf A^T\pi)_a,\label{end:edge-residual}\\
 |\pi_v-\mu b_v'(a_v)|&\le r\mu\ell_v(a_v),
       &r&=16\chi_Qq\le(1024\lambda)^{-1}.
       \label{end:sink-residual}
\end{align}
This takes one shortest-path computation on the logical augmented graph.
For clarity, a failed query first gives a radius
$(9/8)\chi_Qq$ in the stored metric. Multiplication by the exact $\mu$
and a cache error of at most $16\epsilon_{\tr}L_i$ give at most
$2\chi_Qq\mu L_i$. The comparison $L_i\le8\ell_i$ then gives
the displayed conservative radius. The relaxed difference-constraint construction of Lemma~\ref{tool:difference} fits the same residual allowance.

\begin{lemma}[Upper slacks at termination]\label{end:box}
At a failed query,
\begin{equation}\label{end:box-bound}
 J\le4Q^2,\qquad y_a\le B/256,
 \qquad |\pi_v-\pi_w|\le1+\beta\quad(vw\in E(H)),
 \qquad\beta=4\mu/B.
\end{equation}
\end{lemma}
\begin{proof}
Cancel directed cycles in the positive directed flow $y$, obtaining
an acyclic comparison $\bar y$ with the same divergence and
$0\le\bar y_a\le y_a$. Its source-to-demand paths carry total
positive divergence at most
\[
 \sum_v(\Delta_v-a_v)_+\le\tau+N\le2Q.
\]
Hence $\bar y_a\le2Q$. We only use $\bar y$ for comparison, so its entries can be zero.
Let $\xi=y-\bar y\ge0$. It is a circulation, so
$\sum_a v_a\xi_a=0$.

Put $A_a=(U-y_a)^{-1-\alpha}$ and $B_a=y_a^{-1-\alpha}$.
Multiplying the lower side of \eqref{end:edge-residual} by
$\xi_a$ and summing gives
\[
 \sum_a\xi_a
 \le\mu\sum_a\bigl((1+r)B_a-(1-r)A_a\bigr)\xi_a
 \le(1+r)\mu\sum_a y_a^{-\alpha}
 \le(1+r)\mu W_{\ed}.
\]
There are $2m<Q$ directed arcs and $F\ge0$, so $\mu\le J/Q$.
Lemma~\ref{end:weight} therefore yields
\[
 J\le4Qm+(1+r)\mu W_{\ed}
   \le2Q^2+J/2^{13},
\]
which proves $J\le4Q^2$. Every positive $y_a$ is at most $J$,
and the choice of $B$ implies $y_a\le B/256$.

Consequently $A_a<3/B$. The upper side of the residual gives
\[
 v_a\le1+\mu\bigl((1+r)A_a-(1-r)B_a\bigr)
      \le1+4\mu/B.
\]
Both directed orientations of every graph edge are present. Applying
this bound to both gives the bound on potential differences in \eqref{end:box-bound}.
\end{proof}

\begin{lemma}[A feasible potential at $p=1$]\label{end:dual}
If both the cost test and the min-ratio query fail, define
\begin{equation}\label{end:clip-scale}
 M_0=16\lambda\mu,\qquad
 z_v=(\pi_v-M_0)_+,\qquad w_v=\frac{z_v}{1+\beta}
 \quad(v\in S),
\end{equation}
and extend these vectors by zero outside $S$.
Then $w$ is an exactly feasible original dual potential, supported in
$H$, and
\begin{equation}\label{end:dual-gap}
 J-\cD_1(w)<(J-F)/2,
 \qquad \cD_1(w)>F+e/2.
\end{equation}
It can be explicitly output and verified in
$Q^{1+o(1)}\polylog n$ time.
\end{lemma}
\begin{proof}
The empty activation queue gives $a_v<3c_v/4$ on the frontier.
The proof of Lemma~\ref{dual:frontier}, using
\eqref{end:sink-residual}, gives $\pi_v<7\lambda\mu<M_0$ there.
Thus $z$ and $w$ vanish on the frontier. Clipping contracts edge
potential differences, and Lemma~\ref{end:box} shows that division by $1+\beta$
bounds the absolute difference on each known edge by one. The endpoints of every unread
edge both have value zero. Thus $w$ is feasible on the original
graph and is supported on expanded vertices.

We can bound the edge contribution to the gap directly. Equation
\eqref{end:edge-residual} gives
\[
 y_a(1-v_a)\le(1+r)\mu y_a^{-\alpha}.
\]
The two shifts cancel in the inner product with potential differences, so
\begin{equation}\label{end:linear-gap}
 H_{\ed}:=J-\sum_e f_e(\mathsf B^T\pi)_e
     =\sum_a y_a(1-v_a)\le(1+r)\mu W_{\ed}.
\end{equation}
Individual terms can be negative. We need only the upper bound on
their sum. Conservation and $\pi_v-z_v\le M_0$ give
\[
 J-\cD_1(z)\le H_{\ed}+\tau M_0
       +\sum_{v\in H}(d_vz_v-a_v\pi_v)-\sum_{v\in U}a_v\pi_v.
\]
For an expanded vertex $d_v=c_v$, and
$d_vz_v\le c_v(\pi_v)_+\le\sigma_{c_v}(\pi_v)$.
The absorption bounds of Lemma~\ref{dual:sinks} are independent of the
edge objective and apply unchanged. Therefore
\begin{equation}\label{end:raw-gap}
 J-\cD_1(z)\le\mu\left((1+r)(W_{\ed}+W_H)
       +16\lambda\tau+N\lambda\frac{r^2}{1-r}\right)
       <Q\mu/2^{10}.
\end{equation}
Here \eqref{end:weight-bound}, $16\lambda\tau=Q/2^{12}$,
$N<Q$, and $r\le(1024\lambda)^{-1}$ were used.

The upper bound on $J$ controls the loss from rescaling, since
\[
 \beta J\le\frac{16\mu Q^2}{B}
       =\frac{\mu}{2^{12}Q}\le Q\mu/2^{12}.
\]
The linearity of $\cD_1$ now gives
\[
 J-\cD_1(w)=\frac{J-\cD_1(z)+\beta J}{1+\beta}<Q\mu/2.
\]
Since $Q\mu=J-F>e$ at a failed cost test, this is
\eqref{end:dual-gap}.

For verification, check nonnegativity, zero frontier values, the
Lipschitz inequalities on represented edges, and $\cD_1(w)>F$ by one pass over the known graph. The source records and complete-row records
ensure that we have checked every nonzero potential difference. This final pass and the explicit output fit the same work bound.
\end{proof}

\begin{lemma}[Time for one threshold at $p=1$]\label{end:work}
For $0\le F\le U_0=(\tau+2)^4$ and $e=1/64$, one threshold computation returns either $P_1^*\le F+e$ or
an exactly feasible sparse potential with $\cD_1(w)>F$.
Its uniform expected time is
\[
 (Q+T+I)\chi_Q^{O(1)}\poly(\mathcal L)\polylog n
   =\tau^{1+o(1)}\polylog n,
 \qquad T=O(Q\mathcal L/\Gamma),\quad I=O(\tau+R).
\]
The same bounded-retry convention as in Section~\ref{sec:accounting}
gives high-probability completion within the stated order of work.
\end{lemma}
\begin{proof}
Lemmas~\ref{end:descent} and~\ref{end:bank} bound all accepted steps
and prove affordable discovery before each scan. A failed query invokes
Lemma~\ref{end:dual} once. The exact COST exit is independently
checked by materializing the current flow, checking that all source
records are present, conservation, $a_v\le d_v$, and $y_a=x_a+\eta\ge0$
on every directed arc. Check also that every graph edge has its
two opposite records, and evaluate $J\le F+e$.
Equation~\eqref{end:upper-bound} makes this an original-graph bound.
Either check needs one extraction followed by one scan.

Lemma~\ref{end:weight} bounds inverse slack ranges by
$O(\mathcal L\log Q)$. The edge box gives $J\le2m(B+\eta)$,
and every charged endpoint has $\mu\ge e/(2Q)$.
The length and gradient ranges therefore meet the graph-tool
assumptions. The port representation and flow reports of
Section~\ref{sec:tools-proof} apply unchanged. The linear cost is
maintained by fixed path sums and the counter $2m\eta$.

Reports cost
$\chi_Q^{O(1)}T\Gamma/(\epsilon_{\tr}q)=\chi_Q^{O(1)}T/16$.
Update-horizon restarts are paid by the updates, and there are no
scale restarts. The one terminal potential recovery has the bound
of Lemma~\ref{eng:terminal}.

Now $Q=\tau\polylog(\tau+2)$,
$q^{-1},\epsilon_{\tr}^{-1},\Gamma^{-1}=\tau^{o(1)}$, and the
budget gives $T=\tau^{1+o(1)}$. Each incidence creates $O(1)$ records and each absorption barrier
switches at most once, so $I=O(\tau+R)$.
Summing these costs proves the expected bound. As in
Section~\ref{sec:accounting}, we cap the work of each attempt, check
the answer on the known graph, and restart from the initial flow
with fresh randomness if necessary.
\end{proof}

\subsubsection{Exact recovery}\label{sec:exact-proof}

The directed formulation has integer capacities and demands.
The incidence matrix is totally unimodular, so there is an integral
optimal solution. For completeness, take an extreme optimum after
capping each directed arc at $\tau$. Cycle cancellation preserves an
optimum under these caps. If any flows were fractional, the
fractional arcs, including absorption arcs, would form an undirected
subgraph with no vertex of degree one, by conservation and integral
demands. Perturbing in both directions along a cycle in this subgraph
would contradict extremality. Hence $P_1^*$ is an integer.
For the dual, taking the positive part of a feasible potential
preserves the Lipschitz constraints and cannot decrease its value,
as in Lemma~\ref{lem:duality}. Linear programming duality therefore
gives~\eqref{eq:endpoint-pair}.

\begin{proof}[Proof of Theorem~\ref{thm:endpoint}]
Apply Lemma~\ref{end:work} with $e=1/64$ until the bisection
interval has width at most $1/4$. This takes $O(\log(\tau+2))$
calls. Let $w$ be the stored potential. For a uniform
$t\in[0,1)$, the integral vector $u=\lfloor w+t\rfloor$ is
nonnegative and $1$-Lipschitz, and
$\E_t\cD_1(u)=\cD_1(w)>P_1^*-1$. Since the rounded value is
integral and at most $P_1^*$, the best shift attains $P_1^*$.
We find it by the sweep in Section~\ref{sec:endpoint}.

For every optimal primal pair we have
\[
  0=J_1(f)-\cD_1(u)
   =\sum_e\bigl(|f_e|-f_e(\mathsf B^\top u)_e\bigr)
      +\sum_v(d_v-a_v)u_v .
\]
All terms are nonnegative. Thus a nonzero flow uses only edges
with absolute potential difference one, all of which were read.
The stored graph contains all sources and all these edges, so
solving minimum-cost flow on it recovers a global optimum.
Padding with $\tau$ disjoint zero-capacity arcs if needed makes all
capacities and demands polynomial in the local instance size.

The second sum gives $a_v=d_v$ whenever $u_v>0$. Hence
$\vol(\supp u)\le\tau$. Every nonzero-flow edge touches this
support, and every nonzero integer absorption is at least one.
All three outputs therefore have $O(\tau)$ nonzero entries.
The final flow computation uses $\widetilde O(\tau)$ arcs.
Including it in the probability bound of Section~\ref{sec:accounting}
gives the claimed time and success probability.
\end{proof}
\section{Directed diffusion}\label{sec:directed}

Two parts of the undirected argument have different requirements
on the graph. The sweep proof uses only the amount of flow that
must leave a set. The optimization algorithm also needs a way to
update flows when new edges appear. We first prove a sweep bound
that uses only outgoing arcs. We then show how to find an accurate
potential with a linear number of graph queries.

Let $G=(V,E)$ be a strongly connected, simple, unweighted directed
graph with at least two vertices. Opposite arcs are allowed.
Write $d_v^+$ for the out-degree,
$\vol^+(S)=\sum_{v\in S}d_v^+$, and
$\partial^+S=\{vw\in E:v\in S,\ w\notin S\}$.
We access out-degrees and indexed out-neighbors.
The nonnegative integer source has mass
$1\le\tau<\vol^+(V)$, and vertex $v$ can absorb $d_v^+$ units.
With $\mathsf B$ the directed incidence matrix, define
\begin{equation}\label{eq:directed-primal}
 P_{\to}^*=\min_{\mathsf Bf+a=\Delta,\ f\ge0,\ 0\le a\le d^+}
                    \frac1p\sum_{e\in E}f_e^p .
\end{equation}
The directed results below concern $p>1$. We retain
$p'=p/(p-1)$ and use the one-sided conjugate
$h_+(t)=(t)_+^{p'}/p'$.

\subsection{Duality and sweep cuts}

\begin{lemma}\label{lem:directed-duality}
The following identity holds with both optima attained.
\begin{equation}\label{eq:directed-dual}
 P_{\to}^*=\max_{u\ge0}\cD_{\to}(u),\qquad
 \cD_{\to}(u)=(\Delta-d^+)^\top u
                         -\sum_{vw\in E}h_+(u_v-u_w).
\end{equation}
For any optimal primal--dual pair,
$f_{vw}^*=(u_v^*-u_w^*)_+^{1/(p-1)}$ and
$(d_v^+-a_v^*)u_v^*=0$. In particular,
\begin{equation}\label{eq:directed-support}
 \vol^+(\supp u^*)\le\tau,\qquad
             0\le u_v^*\le\tau^p\quad(v\in V).
\end{equation}
\end{lemma}
\begin{proof}
Set $a=\tau d^+/\vol^+(V)$. Strong connectivity allows us to
route $\Delta-a$ by nonnegative flows along directed paths.
Each arc lies on a directed cycle, so adding circulations gives
$f>0$, while $0<a<d^+$. Strict feasibility and Slater's condition~\cite[Section~5.2.3]{BV04}
give strong duality and dual attainment. Coercivity gives primal
attainment. Minimizing the Lagrangian gives
\[
 \Delta^\top\pi-\sum_{vw\in E}h_+(\pi_v-\pi_w)
                         -\sum_vd_v^+(\pi_v)_+ .
\]
Replacing $\pi$ by $\pi_+$ cannot decrease this expression.
Fenchel equality and complementary slackness give the stated
optimality conditions.

Summing absorption over the positive-potential vertices proves
the volume bound. Nonzero optimal flow strictly decreases potential,
so it has no directed cycle. Its path decomposition carries total
source at most $\tau$, giving $f_e^*\le\tau$.
There is a zero-potential vertex because $\vol^+(V)>\tau$.
From any positive-potential vertex, take a simple directed path
to the first zero-potential vertex. It has at most
$|\supp u^*|\le\tau$ arcs. The potential decrease on each arc
is at most $\tau^{p-1}$, proving the height bound.
\end{proof}

We measure a nonempty set by its outgoing conductance
\[
       \phi^+(S)=\frac{|\partial^+S|}{\vol^+(S)}.
\]
On sets of out-volume at most half the total, this equals the
ratio with the smaller of the two out-volumes in its denominator.
We adapt the sweep argument of~\cite{FWY20} to the one-sided
energy in~\eqref{eq:directed-dual}.

\begin{proposition}\label{prop:directed-sweep}
Suppose $\Delta$ is supported on $S$ and
$\Delta_v\le\kappa d_v^+$ for all $v$.
If $u\ge0$, $\vol^+(\supp u)\le\tau$, and
$\cD_{\to}(u)>0$, some nonempty level set
$A=\{v:u_v>t\}$, with $t\ge0$, satisfies
\begin{equation}\label{eq:directed-sweep}
 \phi^+(A)\le
 p'\kappa\left(\frac{\vol^+(S)}
                         {p\,\cD_{\to}(u)}\right)^{1/p}.
\end{equation}
If a nonempty comparison set $C$ satisfies
$\Delta(C)\ge2\vol^+(C)$ and
$\cD_{\to}(u)\ge\theta P_{\to}^*$ for $0<\theta\le1$, then
\begin{equation}\label{eq:directed-cluster}
 \phi^+(A)\le p'\kappa
       \left(\frac{\vol^+(S)}{\theta\vol^+(C)}\right)^{1/p}
                         \phi^+(C)^{\,1-1/p}.
\end{equation}
\end{proposition}
\begin{proof}
Put $H=\sum_{vw\in E}(u_v-u_w)_+^{p'}$,
$U=\sum_vd_v^+u_v^{p'}$, and
$L=(\Delta-d^+)^\top u$.
Positive dual value and strong connectivity imply $H,U,L>0$.
Integration over the level sets of $u^{p'}$ and H\"older's
inequality give
\[
 \min_{t\ge0:\,\{u>t\}\ne\varnothing}\phi^+(\{u>t\})
 \le\frac{\sum_{vw\in E}(u_v^{p'}-u_w^{p'})_+}{U}
 \le p'\left(\frac HU\right)^{1/p'}.
\]
Also $L\le\kappa\vol^+(S)^{1/p}U^{1/p'}$, and optimizing
over positive scalar multiples of $u$ gives
\[
 \cD_{\to}(u)\le\max_{\lambda\ge0}
             \left(\lambda L-\lambda^{p'}H/p'\right)
             =\frac{L^p}{pH^{p-1}}.
\]
Combining these inequalities proves~\eqref{eq:directed-sweep}.

For any feasible flow, summing conservation over $C$ shows that
at least $\vol^+(C)$ units leave $C$. H\"older's inequality on
$\partial^+C$ therefore gives
\[
 P_{\to}^*\ge
 \frac{\vol^+(C)^p}{p|\partial^+C|^{p-1}}
 =\frac{\vol^+(C)}{p\phi^+(C)^{p-1}}.
\]
Substitution proves~\eqref{eq:directed-cluster}.
\end{proof}

For example, let $\alpha,\beta\in(0,1]$ and suppose
$\vol^+(S\cap C)\ge\alpha\vol^+(C)$ and
$\vol^+(S\cap C)\ge\beta\vol^+(S)$.
Choose $\kappa=\lceil2/\alpha\rceil$ and
$\Delta=\kappa d^+\one_S$, with
$\tau=\kappa\vol^+(S)<\vol^+(V)$.
Then~\eqref{eq:directed-cluster} is at most
$p'(3/\alpha)(\theta\beta)^{-1/p}
\phi^+(C)^{1-1/p}$.
An additive approximation with
$\delta\le(1-\theta)P_{\to}^*$ supplies the required dual value.
If its support has out-volume at most $\tau\le\vol^+(V)/2$,
all of its nonempty level sets lie on the smaller-volume side.
We next use this observation to prove the undirected clustering result.

\begin{proof}[Proof of Corollary~\ref{cor:undirected-sweep}]
Replace each undirected edge by two opposite arcs. Out-volume is
then ordinary volume, and
$(u_v-u_w)_+^{p'}+(u_w-u_v)_+^{p'}=|u_v-u_w|^{p'}$.
Hence the two dual objectives coincide. Choose
$\Delta=\lceil2/\alpha\rceil d\one_S$ and apply
Theorem~\ref{thm:main} to the undirected instance with
$\delta=1/(4p\tau)$. Since $\tau\ge2$ and $p$ is fixed, this
accuracy is inverse polynomial in $\tau$.

The potential $u$ need not have support of volume at most $\tau$.
Set $w=(u-\delta)_+$ and $H=\supp w$. By the gap identity
\eqref{eq:flow-potential-gap},
\[
 \sum_{v\in H}(d_v-a_v)u_v\le\delta.
\]
Since $u_v>\delta$ on $H$, it follows that
$\sum_{v\in H}(d_v-a_v)<1$. Thus $\vol(H)<\tau+1$, and integrality
gives $\vol(H)\le\tau$. Truncation contracts every edge difference
and decreases the source term by at most $\tau\delta$. Consequently
\[
  \cD(w)\ge P_p^*-(1+\tau)\delta
           \ge P_p^*-\frac1{2p}\ge P_p^*/2,
\]
where the last step uses $P_p^*\ge\vol(C)/(p\phi(C)^{p-1})\ge1/p$
from the proof of Proposition~\ref{prop:directed-sweep}.

Taking $\theta=1/2$ in~\eqref{eq:directed-cluster} yields the claimed
bound. To find the set, sort the positive values of $w$, add equal
values together, and maintain the cut size from the adjacency lists
of the vertices added. Truncation takes one pass over the sparse output. Once truncated,
the sweep takes $O(\tau\log(\tau+2))$ additional time. Neither $C$
nor $\beta$ is needed by the algorithm.
\end{proof}

\subsection{Optimal graph-query complexity}\label{sec:directed-queries}

The support bound~\eqref{eq:directed-support} suggests a simple
strategy. Increase one coordinate at a time, always staying below
an optimum. Then only vertices in its support can be expanded.
The difficulty is to decide whether to raise a coordinate before
reading its outgoing arcs. For this decision a lower bound on the
derivative suffices.

\begin{theorem}\label{thm:directed-queries}
Fix $p>1$ and $0<\delta\le1$. A deterministic algorithm returns
$u\ge0$ satisfying
\[
      0\le P_{\to}^*-\cD_{\to}(u)\le\delta,
      \qquad \vol^+(\supp u)\le\tau,
\]
using $O(\tau)$ out-degree and indexed out-neighbor queries.
It also returns an additive-$\delta$ estimate of $P_{\to}^*$.
The worst-case query bound is optimal, including for a single seed
and constant additive accuracy.
\end{theorem}
\begin{proof}
Fix an optimal potential $u^*$ and write
$M=\tau^p$, $r=1/(p-1)$, and $\beta=\min\{1,r\}$.
The function $\psi(t)=(t)_+^r$ satisfies
\[
 |\psi(t)-\psi(t')|\le L_p|t-t'|^\beta,\qquad
 L_p=2\max\{1,r\}(M+1)^{\max\{r-1,0\}},
\]
for $t,t'\in[-M-1,M+1]$.
Choose
$\eta=\min\{1,(\delta/(2M\tau L_p))^{1/\beta}\}$.
Start at $u=0$. A vertex is expanded when its coordinate first
increases. At that time read and cache its entire outgoing row.
Let $H=\supp u$ be the expanded set.

Write $g_v(u)=\partial_v\cD_{\to}(u)$. For an expanded vertex,
compute $g_v(u+\eta e_v)$ from the stored rows.
An incoming arc with an unexpanded tail contributes zero,
so its absence from the stored graph does not affect this value.
For an unexpanded vertex, use the lower bound
\begin{equation}\label{eq:directed-coordinate-test}
 \widehat g_v(u)=\Delta_v-d_v^+-d_v^+\eta^r
              +\sum_{w\in H:\,wv\in E}(u_w-\eta)_+^r
              \le g_v(u+\eta e_v).
\end{equation}
It requires only the out-degree and already known incoming arcs.
If either test is positive, increase $u_v$ by $\eta$ and expand
the row if necessary. Test only sources, expanded vertices, and
heads of arcs from expanded vertices. All other vertices have
zero source and no positive-potential in-neighbor, so their test
is nonpositive.

Each $g_v$ is nonincreasing in its own coordinate and
nondecreasing in every other coordinate. Consequently $u\le u^*$
throughout. Indeed, if an accepted increase first put
$u_v+\eta>u_v^*$, then
$g_v(u+\eta e_v)\le g_v(u^*)\le0$, a contradiction.
Thus $H\subseteq\supp u^*$, and at most $\tau$ outgoing
incidences are read. At most $\tau+|\supp\Delta|$ vertices
need a degree query. Cache each degree once.
Every step increases $\sum_vu_v$ by $\eta$, while this sum is
at most $\tau M$, so the process terminates.

At termination, set
$b_v=|\{w\in H:wv\in E\}|$.
The exact test at an expanded vertex and the lower test
at an unexpanded vertex both imply
\[
           (g_v(u))_+\le(d_v^++b_v)L_p\eta^\beta.
\]
For the latter, subtract~\eqref{eq:directed-coordinate-test}
from $g_v(u)$ and use $\eta^r\le\eta^\beta$.
With $S^*=\supp u^*$,
$\sum_{v\in S^*}d_v^+\le\tau$ and
$\sum_{v\in S^*}b_v\le\sum_{w\in H}d_w^+\le\tau$.
Concavity now gives
\[
 P_{\to}^*-\cD_{\to}(u)
 \le g(u)^\top(u^*-u)
 \le M\sum_{v\in S^*}(g_v(u))_+
 \le2M\tau L_p\eta^\beta\le\delta.
\]
Every nonzero arc term in $\cD_{\to}(u)$ has its tail in $H$,
so this objective can be evaluated from the stored rows.
It is the promised value estimate. The lower bound follows from
the single-version instances in
Theorem~\ref{thm:dynamic-lower} and the bidirected reduction
in Corollary~\ref{cor:directed-lower}.
\end{proof}

All outgoing arcs from the returned support have been read.
Sorting the positive coordinates and maintaining the outgoing
boundary therefore finds the best level set in
$O(\tau\log(\tau+2))$ additional arithmetic operations.
Under the seed-overlap assumptions following
Proposition~\ref{prop:directed-sweep}, take $\delta=1/(2p)$.
The cut lower bound in its proof gives $P_{\to}^*\ge1/p$,
so the returned dual value is at least $P_{\to}^*/2$.
The same $O(\tau)$ graph queries thus suffice to find a set of
out-volume at most $\tau$ and outgoing conductance at most
\[
       \frac{3p'\,2^{1/p}}{\alpha\beta^{1/p}}\,
                              \phi^+(C)^{1-1/p}.
\]

The bidirected representation also gives an $O(\tau)$ query
bound for the undirected problem. The proof allows up to
$\tau M/\eta$ coordinate increases. Even at $p=2$ the arc relation
$f_{vw}=(u_v-u_w)_+$ depends on which arcs carry flow, and the
query argument gives no almost-linear bound on the arithmetic work.
\section{Edge insertions and deletions}\label{sec:dynamic}

We now fix the vertex labels and the source $\Delta$, and allow
the input graph to change. An update inserts or deletes one edge
and gives its endpoints. After each update the algorithm may query
the degrees and indexed neighbors of the current graph. Absorption
capacities are its current degrees. Every version is connected and
satisfies $\tau<\vol(G)$. The algorithm can retain all information
it has read. Initialization, updates, and answers all count toward
the total work.

In this model a new edge can connect the seed to an unexplored
region. The upper bound simply solves each version from scratch.
The lower bound arranges that a different region matters in each
round, even though the query asks for a single number.

\subsection{Recomputation}

\begin{theorem}\label{thm:dynamic-upper}
Fix $p>1$ and $C,A,K>0$. For $\tau^{-C}\le\delta\le1$ and
at most $T\le n^K$ edge insertions and deletions, a local algorithm
returns after each update a feasible pair $(f,a)$ and $u\ge0$ with
\[
                   J_p(f)-\cD(u)\le\delta.
\]
With probability at least $1-n^{-A}$, all answers are correct
and their total running time, including initialization, is
\begin{equation}\label{eq:dynamic-work}
          (T+1)\tau^{1+o_{p,C}(1)}\polylog n.
\end{equation}
At $p=1$, the same bound holds for exact integer optimal flows,
absorptions, and optimal potentials.
If only graph queries are counted, additive approximations of
the potential objective and of the optimal value can instead be
returned using $O((T+1)\tau)$ queries for $p>1$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:dynamic-upper}]
Apply Theorem~\ref{thm:main} independently to the initial
graph and to each subsequent version. At $p=1$, apply
Theorem~\ref{thm:endpoint}. Use fresh randomness after each update
and a failure exponent larger than $A+K+2$. Conditional on the
preceding transcript, the next input is fixed, so the static
guarantee applies also to updates chosen from earlier answers.
A union bound proves~\eqref{eq:dynamic-work} and correctness.
For the graph-query bound, apply
Theorem~\ref{thm:directed-queries} to the bidirected representation
of each version. One out-neighbor query is one original neighbor
query.
\end{proof}

\subsection{A query lower bound}

We attach the seed to a long path leading to a hub that can absorb
the entire source. A degree-preserving change near the start of the
path creates a shortcut to the hub. The two instances have very
different optimum costs. To tell them apart the algorithm has to
inspect one of four adjacency lists. We arrange disjoint groups of
four lists for each possible shortcut and each round.

Write $P_p(G;m)$ for the optimum with source $m e_s$, and
$\cD_{G,m}$ for its dual objective.
For $p=1$, potentials must additionally satisfy the edge
Lipschitz inequalities in~\eqref{eq:endpoint-pair}.

\begin{theorem}\label{thm:dynamic-lower}
Fix $p\ge1$. For every sufficiently large $\tau$ divisible by four
and every positive integer $b$, there are graphs with
$n=\Theta_p((b+1)\tau)$ and a common sequence of $T=2b$ edge
insertions and deletions with the following property.
The source is always $\tau e_s$, every version is connected,
and absorption capacities are the current degrees.
Any randomized algorithm with success probability at least $2/3$
on every input at each requested version must make
$\Omega_p(T\tau)$ expected graph queries in total.
The bound holds separately for each task below.
\begin{enumerate}[label=(\roman*)]
 \item distinguish $P_p(G;\tau)\le F/2$ from
       $P_p(G;\tau)\ge2F$, for a supplied fixed threshold $F$,
 \item return an estimate in $[P_p(G;\tau)/2,2P_p(G;\tau)]$,
       or an estimate of additive error at most one,
 \item return only $u_s$ from any feasible potential with
       $P_p(G;\tau)-\cD_{G,\tau}(u)\le1$,
 \item return only the signed flow on a specified edge from any
       feasible flow with $J_p(f)\le2P_p(G;\tau)$, or with
       $J_p(f)\le P_p(G;\tau)+1$.
\end{enumerate}
The queries include initialization and all answers.
The sequence, all vertex degrees at each version, and the
edges designated for output may all be given in advance.
\end{theorem}
\begin{proof}
Put $k=\lfloor\tau/2^{2p+8}\rfloor$ and $r=\tau/4$.
Create a hub $h$ with $2\tau$ private leaves and a seed $s$
initially adjacent only to $h$. For each $i=1,\ldots,b$, add
a private path
\[
                 x_{i,1}-x_{i,2}-\cdots-x_{i,\tau}-h .
\]
For each $j=1,\ldots,k$, add two private vertices $y_{ij},z_{ij}$
and the triangle $h-y_{ij}-z_{ij}-h$.
Call this graph $G_0$.
For each pair $(i,j)$, form $G_{ij}$ by replacing
\[
 \{x_{i,2j-1}x_{i,2j},\,y_{ij}z_{ij}\}
 \quad\text{with}\quad
 \{x_{i,2j-1}y_{ij},\,x_{i,2j}z_{ij}\}.
\]
Both pieces of the broken path remain connected to $h$.
Every degree is preserved. Keep each replacement neighbor in the
same indexed slot. The two graphs then differ in one entry in each
of four rows, and the four-row sets are disjoint over all $(i,j)$.
In particular, the hub row is identical in every graph.

Round $i$ inserts $sx_{i,1}$ and deletes the seed's previous edge,
which is $sh$ in the first round and $sx_{i-1,1}$ thereafter.
Both edits preserve connectivity. Request an answer after the
second edit of each round.
In round $i$, the seed is a leaf attached to block $i$.
All instances have the same labels, degrees, and update messages.

On $G_0$ at this version, the prefix before the $\ell$th edge
of the path from $s$ has absorption capacity $1+2(\ell-1)$.
For $1\le\ell\le r$, at least $\tau/2$ units must cross this
single boundary edge. Therefore
\begin{equation}\label{eq:dynamic-large}
           P_p(G_0;\tau)\ge
                 \frac{\tau^{p+1}}{2^{p+2}p}=:W .
\end{equation}
On $G_{ij}$ at the same version, there is a path from $s$ to $h$
of length $2j+1$, through $y_{ij}$.
Since $d_h\ge2\tau$, all source mass $m\le2\tau$ can be sent
along this path and absorbed at $h$. For sufficiently large $\tau$,
$2k+1\le3\tau/2^{2p+8}$, so
\begin{equation}\label{eq:dynamic-small}
 P_p(G_{ij};m)\le(2k+1)m^p/p,\qquad
                     P_p(G_{ij};2\tau)\le3W/64<W/8 .
\end{equation}
The threshold $F=W/3$ gives (i).
The acceptable ranges for the estimates in (ii) are disjoint
between~\eqref{eq:dynamic-large} and~\eqref{eq:dynamic-small}.
Here and below the notation refers to the graph at round $i$.

For (iii), nonnegativity of the capacity and energy terms gives
$\cD_{G,\tau}(u)\le\tau u_s$. Thus a valid answer on $G_0$
satisfies $\tau u_s\ge W-1$.
On $G_{ij}$, weak duality with source mass $2\tau$ gives
\[
 \tau u_s=\cD_{G,2\tau}(u)-\cD_{G,\tau}(u)
 \le P_p(G_{ij};2\tau)-\cD_{G,\tau}(u)
 \le W/8+1 .
\]
The same argument applies at $p=1$, since the feasible potential
set is independent of the source mass. The actual source supplied
to the algorithm is always $\tau e_s$.

For (iv), query $x_{i,r}x_{i,r+1}$, oriented toward increasing
indices. On $G_0$, conservation gives
$f_r\ge\tau-1-2r>\tau/3$.
On $G_{ij}$, the segment from $x_{i,2j}$ to $x_{i,r+1}$
has no source or branch in its interior. Its signed edge flows
are nonincreasing toward increasing indices.
If $f_r\ge\tau/3$, at least $r-2j+1\ge\tau/8$ edges carry
that much flow, and hence
\[
 J_p(f)\ge\frac{\tau^{p+1}}{8\cdot3^p p}
        >2(2k+1)\tau^p/p\ge2P_p(G_{ij};\tau).
\]
For sufficiently large $\tau$ the same lower bound exceeds
$P_p(G_{ij};\tau)+1$.
Thus the valid coordinate ranges are disjoint as well.

Couple the runs on $G_0$ and $G_{ij}$ with the same random bits.
Until a query touches one of their four differing rows, the
transcripts and answers coincide. With probability at least $1/3$,
both runs answer correctly at round $i$, since each succeeds
with probability at least $2/3$. On this event their answers
must differ, so a row in that four-row set has already been
queried. On the single input $G_0$, each of the $bk$
disjoint row sets is therefore queried with probability at least
$1/3$. Each query touches at most one such set, giving an expected
total of at least $bk/3=\Omega_p(T\tau)$.

This argument counts queries made in advance as well as those
made during the round. It permits arbitrary retained information.
The number of row sets touched is at most $bk$, so it is at least
$bk/6$ with probability at least $1/5$.
For $b=1$, the final versions alone also give a static
$\Omega_p(\tau)$ query lower bound by the same coupling argument.
\end{proof}

\begin{corollary}\label{cor:directed-lower}
The lower bound in Theorem~\ref{thm:dynamic-lower} also holds for
strongly connected directed graphs with out-degree absorption
capacities, with four arc edits per round. In (iv) the queried
quantity is the net flow on a pair of opposite arcs.
For $p>1$, additive approximation of the potential objective
and of the optimal value has optimal worst-case total graph-query
complexity $\Theta_p(T\tau)$ on these size families, in both
the directed and undirected models.
\end{corollary}
\begin{proof}
Replace every undirected edge by a pair of opposite arcs.
Out-degrees equal the original degrees.
For nonnegative flows $a,b$ on opposite arcs,
$a^p+b^p\ge|a-b|^p$. Conversely, a signed undirected flow can
be sent on just one of the arcs with equal cost.
Thus the primal optima coincide, and
$h_+(t)+h_+(-t)=|t|^{p'}/p'$ identifies the potentials when
$p>1$. At $p=1$, the two directed inequalities give
$|u_v-u_w|\le1$.

Insert both arcs of the new seed edge before deleting either
arc of the old edge. Every intermediate version is strongly
connected. Ask for answers only after each pair of arc edits
is complete. At every intermediate version, the two instances
still differ only in the in- and out-neighbor rows of the same
four vertices. The disjoint-row coupling proves the lower bound,
even with indexed in-neighbor queries.
The upper bound follows by rerunning
Theorem~\ref{thm:directed-queries}.
\end{proof}

Theorems~\ref{thm:dynamic-upper} and~\ref{thm:dynamic-lower}
make recomputation optimal in its dependence on $\tau$, up to
subpolynomial and logarithmic factors, for fully dynamic
undirected local diffusion with charged initialization.
Taking $T=\Theta(\tau)$ gives $n=\Theta_p(\tau^2)$ and rules out
a total-work bound
$(T+\tau)^{1+o(1)}\polylog n$ for this task.
For general directed graphs, the matching upper bound established
here concerns graph queries.

\stitle{Preprocessing and changed coordinates.}
If initialization costs $P_{\rm init}$ and the amortized update
and answer costs are $t_u,t_q$, respectively, the construction
gives
\[
             P_{\rm init}+2b\,t_u+b\,t_q\ge c_p b\tau
\]
for a constant $c_p>0$.
Its graph has $\Theta_p(b\tau)$ edges, so a full initial scan
can pay this entire lower bound.
The argument leaves open the update time for an implicit solution
after a full initial scan.

If each changed flow coordinate must be reported, a linear
per-update lower bound holds even after arbitrary preprocessing.
Use the path $s-x_1-\cdots-x_\tau-h$, give $h$ another
$2\tau$ leaves, and repeatedly insert and delete $sh$.
Without $sh$, every feasible flow carries more than $\tau/3$
on each edge $x_\ell x_{\ell+1}$ with
$\tau/8\le\ell\le\tau/4$.
With $sh$, the optimum is at most $\tau^p/p$.
If any one of these edges still carries at least $\tau/3$
toward increasing indices, conservation along the path forces
at least $\tau/8$ preceding edges to do so. This costs
$\Omega_p(\tau^{p+1})$, exceeding twice the optimum for large
$\tau$. Hence $\Omega(\tau)$ coordinates change after each edit,
even for feasible two-approximate flows.
\Needspace{16\baselineskip}
\section{Concluding remarks}\label{sec:conclusion}

For a fixed undirected graph, the source mass bounds the volume of
the optimal support. Our algorithm shows that the same parameter
also controls the total work of finding and optimizing over a
sufficient region, up to subpolynomial and logarithmic factors.
We believe it is very likely that a nearly linear running time of
$\widetilde O(\tau)$ can be achieved for every fixed $p\ge1$, and
we will update this result in a subsequent version of the paper.

On directed graphs, the coordinate algorithm in
Section~\ref{sec:directed-queries} needs only $O(\tau)$ graph queries.
Can we achieve almost-linear total time using only outgoing adjacency
lists? For graphs subject to updates, Section~\ref{sec:dynamic} shows
that a new edge can repeatedly force an algorithm to explore fresh
parts of the graph. Whether fast updates are possible after a full
initial scan remains open for implicit solutions.
\clearpage
\renewcommand{\bibliofont}{\small\interlinepenalty=10000}
\newcommand{\etalchar}[1]{$^{#1}$}

\end{document}